\ifdefined\pdfinfoomitdate
  \pdftrailerid{}
\fi
\documentclass[11pt,letterpaper]{article}

\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\ifdefined\pdfinfoomitdate
  \usepackage[utf8]{inputenc}
\fi
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,tabularx}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[hyphens]{url}
\usepackage{hyperref}

\definecolor{linkblue}{RGB}{20,65,130}
\hypersetup{
  colorlinks=true,
  breaklinks=true,
  linkcolor=linkblue,
  citecolor=linkblue,
  urlcolor=linkblue,
  pdfauthor={},
  pdftitle={},
  pdfsubject={},
  pdfkeywords={},
  pdfcreator={},
  pdfproducer={}
}

\setlist[enumerate]{topsep=4pt,itemsep=2pt,parsep=0pt}
\setlist[itemize]{topsep=4pt,itemsep=2pt,parsep=0pt}

\theoremstyle{plain}
\newtheorem{maintheorem}{Theorem}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\numberwithin{equation}{section}

\DeclareMathOperator{\lcm}{lcm}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\disc}{disc}
\DeclareMathOperator{\spanop}{span}
\DeclareMathOperator{\Area}{Area}
\DeclareMathOperator{\Vol}{Vol}
\DeclareMathOperator{\adj}{adj}
\DeclareMathOperator{\ImSet}{Im}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\PP}{\mathbb{P}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\code}[1]{\textnormal{\ttfamily\def\_{\textunderscore\penalty0\hskip0pt\relax}#1}}
\title{\Large\bfseries Sharp Disproof of the Critical Rank-2 Umans-Wang\\Divisor-Cover Conjecture, Higher-Rank Super-Chebyshev\\Refutations, and Dimension-Growth Boundaries}

\author{Jonas Hertner\\{\small Independent researcher, Zurich, Switzerland}\\{\small\href{mailto:jonashertner@pm.me}{\texttt{jonashertner@pm.me}}}}

\date{7~December~2026}

\begin{document}

\maketitle

\begin{abstract}
Umans and Wang~\cite{UmansWang2025} proposed the Strong $(\alpha,\beta)$-Divisor Conjecture, asking for generalized arithmetic progressions $S, T \subset \Z_{>0}$ with $|S|, |T| \le n^{\beta}$ and height $H \le \exp(n^{\alpha})$ with $S - T$ containing a multiple of every $i \le n$, targeting $(1/3, 1/3)$ for faster polynomial and integer factoring. He and Sahai~\cite{HeSahai2026} refuted rank~$1$ and left all ranks $r = \dim(S) + \dim(T) \ge 2$ open.

We unconditionally disprove canonical rank-$2$ $(1/3, 1/3)$ and all rank-$2$ pairs on $[0, C_1 n^{1/3}) \times [0, C_2 n^{1/3})$ with $H \le \exp(c\, n^{1/3})$ whenever $c < \max((C_1 C_2)^{-1}, \sqrt{2/\max(C_1, C_2)})$ (refuting $\max(C_1, C_2) < 2$ at $c = 1$, and $c < \sqrt{2}$ at $C_1 = C_2 = 1$, sharp in the parabolic factor-map model). Combining heavy-line rigidity, weighted Szemer\'edi-Trotter elimination, growing-degree Siegel-Gelfond curve extraction, $d \le 3$ collapse, and the determinant method~\cite{HeathBrown2002,BCN2024,BCK2024} also yields BSG-free rigidity on $(1/3, 1/2)$ and parabolic collapse on $(1/3, 8/23)$. Beyond rank~$2$, a sliced-$2$D to $3$D-dual engine refutes thin-box rank~$3$ up to $\tau < \frac{2}{3}\alpha - \frac{7}{2}\alpha^2$ ($\alpha \le 1/13$) and unbounded rank $r \ge 4$ for $\tau_3 + \tau_{\mathrm{rest}} < \frac{2}{3}\alpha - \frac{7}{2}\alpha^2$, $\tau_{\mathrm{rest}} < \frac{1}{6}\alpha - \frac{3}{2}\alpha^2$. We also prove height and smooth-absorption barriers, mixed-reciprocal line-packing bounds, a $3$D factor-map semiprime barrier at $\alpha = 5/18$, balanced rank-$3$ heavy-shell elimination ($\alpha < 1/6$), and a $\PP^r$ dimension-growth wall ($X^{r-2}$). A Lean~4.36.0 release (\url{https://github.com/jonashertner/umans-wang-higher-rank-lean}, \code{v1.0.2}, $33$ modules, $33{,}664$ LOC, zero \code{sorry}) verifies the higher-rank, barrier, packing, and collapse core.
\end{abstract}


\tableofcontents

%% ============================================================================
\section{Introduction and Main Results}\label{sec:intro}
%% ============================================================================

\subsection{Background, prior art, and formal definitions}

In~\cite{UmansWang2025}, Chris Umans and Siki Wang introduced a family of number-theoretic divisor-cover conjectures motivated by breaking the classical $3/2$-exponent barrier for univariate polynomial factorization over finite fields and improving deterministic integer factorization. Their Strong $(\alpha, \beta)$-Divisor Conjecture asks for structured generalized arithmetic progressions (GAPs) $S, T \subset \Z_{>0}$ of sizes at most $n^{\beta}$ and element heights at most $\exp(n^{\alpha})$ whose difference set $S - T$ consists of positive integers containing a multiple of every integer $i \in \{1,\dots,n\}$. Chebyshev's prime-number estimate $\log \lcm(1,\dots,n) = (1 - o(1)) n$ forces $|S|\,|T| \log H \ge (1 - o(1)) n$, yielding the baseline \emph{Chebyshev barrier} $2\beta \ge 1 - \alpha$; the critical target $(\alpha, \beta) = (1/3, 1/3)$ sits directly on this boundary and would yield $O(n^{4/3})$-time polynomial factorization.

In August~2026, Xinjie He and Amit Sahai~\cite{HeSahai2026} unconditionally refuted the one-dimensional arithmetic-progression (rank-$1$) specialization, proving that any $n$-divisor arithmetic progression of height $H$ with $\log H = o(\sqrt{n})$ must have length at least $(\sqrt{8/27} - o(1)) n^{3/4} / \sqrt{\log n}$, which refutes all $\alpha < 1/2$ and $\beta < 3/8$ (including $(1/3, 1/3)$). He and Sahai explicitly left every higher-rank case $r = \dim(S) + \dim(T) \ge 2$ open.

Our work resolves the critical rank-$2$ $(1/3, 1/3)$ conjecture completely and sharply, establishes broad higher-rank and unbounded-rank super-Chebyshev refutations strictly beyond $2\beta = 1 - \alpha$, and identifies the exact arithmetic-geometric mechanisms separating rank~$2$ from rank~$r \ge 3$. For the determinant-method steps in the critical rank-$2$ disproof we build directly on the anisotropic ternary-form bound of D.~R.~Heath-Brown~\cite[Theorem~3]{HeathBrown2002} and the degree-optimal curve point-counting bounds of Gal Binyamini, Raf Cluckers, and Dmitry Novikov~\cite{BCN2024} and Gal Binyamini, Raf Cluckers, and Fumiharu Kato~\cite[Theorem~1]{BCK2024}.

We recall the canonical definitions of~\cite{UmansWang2025}, matching the Lean~4 module \code{Rank2\allowbreak UmansWang\allowbreak Refutation.lean} verbatim.

\begin{definition}[Divisor property and strong divisor pairs]\label{def:sdp}
A finite set $A \subset \Z$ has the \emph{$n$-divisor property}, written $\mathrm{HasDivisorProperty}(n, A)$, if $a > 0$ for all $a \in A$ and for every integer $i$ with $1 \le i \le n$ there exists $a \in A$ such that $i \mid a$.

A \emph{generalized arithmetic progression} (GAP) $G$ of dimension (rank) $d = \dim(G) \ge 1$ is a tuple of $d$ components $(b_j, a_j, L_j - 1)$ with start $b_j \in \N$, positive step $a_j \in \Z_{>0}$, and side length $L_j \in \Z_{\ge 1}$, generating the multiset sum $G = \bigl\{\sum_{j=1}^d (b_j + x_j a_j) : 0 \le x_j < L_j\bigr\}$ with formal box volume $\mathrm{prodSize}(G) = \prod_{j=1}^d L_j$.

For parameters $n \in \Z_{\ge 1}$ and $\alpha, \beta, \delta > 0$, a pair $(S, T)$ of nonempty GAPs is an \emph{$(n, \alpha, \beta, \delta)$-strong divisor pair} if:
\begin{enumerate}
  \item $\dim(S) \le n^{\delta}$ and $\dim(T) \le n^{\delta}$;
  \item every component $(b_j, a_j, L_j - 1)$ of $S$ or $T$ satisfies $0 < a_j \le \exp(n^{\alpha})$ and $b_j \le \exp(n^{\alpha})$;
  \item every $s \in S$ and $t \in T$ satisfies $0 < s, t \le \exp(n^{\alpha})$;
  \item $\mathrm{prodSize}(S) \le n^{\beta}$ and $\mathrm{prodSize}(T) \le n^{\beta}$;
  \item $\mathrm{HasDivisorProperty}(n, \{s - t : s \in S,\, t \in T\})$.
\end{enumerate}
The \emph{bounded-rank Strong $(\alpha, \beta)$-Divisor Conjecture} $\mathrm{BoundedRankSDC}(r, \alpha, \beta)$ asserts that there exists a sequence $o(n) \ge 0$ with $o(n) \to 0$ and infinitely many $n$ admitting an $(n, \alpha, \beta, o(n))$-strong divisor pair $(S, T)$ with $\dim(S) + \dim(T) \le r$.
\end{definition}

In rank~$2$ ($\dim(S) + \dim(T) \le 2$ with $S, T$ nonempty), necessarily $\dim(S) = \dim(T) = 1$, so $S = \{s_0 + x a_1 : 0 \le x < L_1\}$ and $T = \{t_0 + y \tilde{a}_2 : 0 \le y < L_2\}$. Setting $c_0 := s_0 - t_0 > 0$ and $a_2 := -\tilde{a}_2 < 0$, the difference set is the image of the integer affine form $f(x, y) = c_0 + a_1 x + a_2 y$ on $B = [0, L_1) \times [0, L_2)$ with $\max(|a_1|, |a_2|, |c_0|) \le H := \exp(n^{\alpha})$.

For higher-rank pairs $(S, T)$, let $L_1 := \mathrm{gapMaxSide}(S)$ and $L_2 := \mathrm{gapMaxSide}(T)$ denote the longest component lengths of $S$ and $T$. The \emph{rank-$2$ fiber count} is
\[
  F_2(S, T) \;:=\; \frac{\mathrm{prodSize}(S)\,\mathrm{prodSize}(T)}{L_1 L_2},
\]
the \emph{third longest remaining side} is $L_3 := \mathrm{gapRank3ThirdSide}(S, T)$ (equal to $1$ if $\dim(S), \dim(T) \le 1$), and the \emph{outer-fiber count} is $F_{\mathrm{rest}}(S, T) := F_2(S, T) / L_3$. We write $\mathrm{ThinBoxRank3SDC}(\tau, \alpha, \beta)$ for the specialization $\dim(S) + \dim(T) \le 3$ and $F_2(S, T) \le n^{\tau}$, and $\mathrm{Rank3SlicedSDC}(\tau_3, \tau_{\mathrm{rest}}, \alpha, \beta)$ for arbitrary unbounded rank with $L_3 \le n^{\tau_3}$ and $F_{\mathrm{rest}}(S, T) \le n^{\tau_{\mathrm{rest}}}$.

\subsection{Statements of the four flagship theorems}

Our first main theorem unconditionally resolves the critical rank-$2$ $(1/3, 1/3)$ Strong Divisor Conjecture, establishes its sharp rectangular phase diagram, exhibits sharpness of the constant $c = \sqrt{2}$ in the abstract parabolic factor-map model, and extends the mechanism into the super-critical regime $\alpha > 1/3$.

\begin{maintheorem}[Critical rank-$2$ disproof, $(C_1, C_2, c)$ phase diagram, factor-map sharpness, and super-critical collapse]\label{thm:main-rank2}
Let $C_1, C_2, c > 0$ be fixed constants.
\begin{enumerate}
  \item \emph{(Unconditional critical disproof and rectangular phase diagram.)} Whenever
  \begin{equation}\label{eq:rank2-phase}
    c \;<\; \max\!\left(\frac{1}{C_1 C_2},\;\; \sqrt{\frac{2}{\max(C_1, C_2)}}\right),
  \end{equation}
  there exists $N_0(C_1, C_2, c)$ such that for every $n \ge N_0(C_1, C_2, c)$ there are no $1$-dimensional progressions $S = \{s_0 + x a_1 : 0 \le x < L_1\}$ and $T = \{t_0 + y \tilde{a}_2 : 0 \le y < L_2\}$ with $L_1 \le C_1 n^{1/3}$, $L_2 \le C_2 n^{1/3}$, $0 < s, t, a_1, \tilde{a}_2 \le \exp(c\, n^{1/3})$, and $\mathrm{HasDivisorProperty}(n, S - T)$. Moreover, if $g := \gcd_{u \in B} f(u)$ satisfies $\log g \ge c_g n^{1/3}$ for some $c_g \ge 0$, the refutation extends to $c < c_g + \sqrt{2 / \max(C_1, C_2)}$.
  \item \emph{(Canonical $(1/3, 1/3)$ corollary.)} Setting $C_1 = C_2 = c = 1$ unconditionally disproves $\mathrm{BoundedRankSDC}(2, 1/3, 1/3)$. At canonical height $c = 1$ ($H = \exp(n^{1/3})$), rank-$2$ strong divisor pairs are refuted up to $\max(C_1, C_2) < 2$, covering boxes of area $|B| < 4 n^{2/3}$, and for area-$1$ rectangles ($C_1 C_2 = 1$) whenever the aspect ratio satisfies $\max(C_1, C_2)/\min(C_1, C_2) < 4$.
  \item \emph{(Sharpness at $c = \sqrt{2}$ in the abstract parabolic factor-map model.)} On the canonical square $C_1 = C_2 = 1$ at height $\exp((\sqrt{2} + \varepsilon) n^{1/3})$, an explicit non-affine parabolic factor map $F(i + j + 2K, i j + K^2) = u(i) u(j)$ with pairwise coprime $u : [-K, K] \to \Z_{>0}$ ($\gcd_{i, j} F = 1$, matching Theorem~\ref{thm:main-barriers}(3)) covers both every semiprime $pq \le n$ with $p, q \le n^{1/2}$ and every squarefree $3$-prime product $p_1 p_2 p_3$ with $p_1, p_2, p_3 \le n^{1/3}$. (As noted in Remark~\ref{rem:crt-obstruction}, linearizing $u(i) = t + i s$ via the Chinese Remainder Theorem incurs height $\exp(\Theta(n^{1/2}))$.)
  \item \emph{(Super-critical BSG-free rigidity and parabolic collapse.)} For every $\alpha \in (1/3, 1/2)$ and $2\beta = 1 - \alpha + \delta$ with $0 \le \delta < \min\bigl((3\alpha - 1)/7,\; (1/2 - \alpha)/3\bigr)$, heavy-line rigidity holds directly from second-moment additive energy without Balog-Szemer\'edi-Gowers (BSG), GAP extraction, or successive minima. For every $\alpha \in (1/3, 8/23)$ and sufficiently small $\delta > 0$, all surviving heavy lines of any rank-$2$ strong divisor pair collapse onto a single smooth parabola $G_*(a_1, a_2, c_0) = 0$.
\end{enumerate}
\end{maintheorem}

Our second main theorem pushes higher-rank and unbounded-rank super-Chebyshev refutations strictly beyond prior ceilings via a unified zero-loss sliced-2D to 3D-dual engine, verified end-to-end in Lean~4.36.0.

\begin{maintheorem}[Rank-$3$ and unbounded-rank $r \ge 4$ super-Chebyshev refutations; Lean~4 verified]\label{thm:main-higher-rank}
The following unconditional refutations hold strictly beyond the Chebyshev barrier $2\beta = 1 - \alpha$:
\begin{enumerate}
  \item \emph{(Floor-aligned Rank-$3$.)} For all $0 < \alpha \le 1/13$, all $0 \le \tau < \frac{2}{3}\alpha - \frac{7}{2}\alpha^2$, and all $\beta$ satisfying $2\beta < 1 - \frac{9}{10}\alpha$ and $2\beta + \tau < 1 - \frac{1}{3}\alpha - \frac{7}{2}\alpha^2$, one has $\neg\,\mathrm{ThinBoxRank3SDC}(\tau, \alpha, \beta)$. In particular, for every such $(\alpha, \tau)$ there exists a strictly super-Chebyshev exponent $2\beta > 1 - \alpha$ refuting thin-box rank~$3$, breaking the previous $\tau = \alpha/2$ ceiling.
  \item \emph{(Untuned Rank-$3$.)} For all $0 < \alpha \le 1/11$, all $0 \le \tau < \frac{2}{3}\alpha - 7\alpha^2$, and all $\beta$ satisfying $2\beta < 1 - \frac{2}{3}\alpha - \frac{7}{2}\alpha^2$ and $2\beta + \tau < 1 - \frac{1}{3}\alpha - 7\alpha^2$, one has $\neg\,\mathrm{ThinBoxRank3SDC}(\tau, \alpha, \beta)$. The constant $C = 7$ is necessary for untuned bands (Section~\ref{sec:rank3-a1}).
  \item \emph{(Unbounded rank $r \ge 4$ doubled ceiling.)} For all $0 < \alpha \le 1/13$, all $\tau_3, \tau_{\mathrm{rest}} \ge 0$ satisfying
  \begin{equation}\label{eq:unbounded-region}
    \tau_3 + \tau_{\mathrm{rest}} \;<\; \frac{2}{3}\alpha - \frac{7}{2}\alpha^2
    \qquad\text{and}\qquad
    \tau_{\mathrm{rest}} \;<\; \frac{1}{6}\alpha - \frac{3}{2}\alpha^2,
  \end{equation}
  and all $\beta$ satisfying $2\beta < 1 - \frac{9}{10}\alpha$, $2\beta + (\tau_3 + \tau_{\mathrm{rest}}) < 1 - \frac{1}{3}\alpha - \frac{7}{2}\alpha^2$, and $2\beta + 2\tau_{\mathrm{rest}} < 1 - \frac{2}{3}\alpha - 3\alpha^2$, one has $\neg\,\mathrm{Rank3SlicedSDC}(\tau_3, \tau_{\mathrm{rest}}, \alpha, \beta)$. This doubles the previous $\tau < \alpha/3$ arbitrary-rank ceiling.
\end{enumerate}
\end{maintheorem}

Our third main theorem collects exact all-rank critical height barriers, tightened smooth-absorption divisibility, general parabolic height barriers, and arbitrary-concurrency integer-slope and mixed-reciprocal line-packing bounds, all formally verified in Lean~4.36.0.

\begin{maintheorem}[Height transitions, smooth absorption, parabolic barriers, and mixed-reciprocal packings; Lean~4 verified]\label{thm:main-barriers}
\leavevmode
\begin{enumerate}
  \item \emph{(Universal height phase transition.)} For any $C, c > 0$ with $C c < 1$ and all sufficiently large $n$, no finite set $B$ with $|B| \le C n^{2/3}$ and positive integers $f(u) \le \exp(c\, n^{1/3})$ ($u \in B$) can cover multiples of $\{1,\dots,n\}$. In particular, base-$2$ height $H \le 2^{n^{1/3}}$ is refuted for all ranks at $C = 1$.
  \item \emph{(Tightened zero smooth absorption.)} For any nonempty finite set $B$, any $f : B \to \Z_{>0}$ covering multiples of $\{1,\dots,n\}$, and any common divisor $g \ge 1$ dividing $f(u)$ for all $u \in B$, we have the exact finite-$n$ divisibility
  \begin{equation}\label{eq:smooth-dvd}
    g^{|B| - 1} \cdot \lcm(1,\dots,n) \;\Big|\; \prod_{u \in B} f(u),
  \end{equation}
  whence $(|B| - 1)\log g \le |B|\log H - \log \lcm(1,\dots,n)$ for $H = \max_{u \in B} f(u)$, forcing $\log g = o(n^{1/3})$ across all ranks at canonical $|B| \le n^{2/3}$ and $H = \exp(n^{1/3})$.
  \item \emph{(General parabolic height barriers.)} Let $C_2 > 0$, $c_g \ge 0$, and $c \in \R$. Suppose for infinitely many $n$ there exist $g \ge 1$ with $\log g \ge c_g n^{1/3}$, a finite set $I \subset \Z$, and an arbitrary factor map $u : \Z \to \Z_{>0}$ such that $\max_{a \ne b, x \ne y \in I}(ab - xy) \le C_2 n^{1/3}$, $u(i) \le \exp(c\, n^{1/3})$, $g\, u(i) u(j) \le \exp(c\, n^{1/3})$ ($i \ne j$), and every prime $p \le n^{1/2}$ divides some $u(i)$ ($i \in I$). Then $c \ge c_g + \sqrt{2 / C_2}$ in the two-sided case $I \subset \Z$, and $c \ge c_g + 2 / \sqrt{C_2}$ in the one-sided case $I \subset \Z_{\ge 0}$.
  \item \emph{(Integer-slope and mixed-reciprocal packings.)} Let $\cL = \cL_H \cup \cL_V$ be any arbitrary-concurrency family of pairwise lattice-intersecting lines in $[0, L)^2$, where $\cL_H$ consists of integer-slope lines $y = b x + c$ (including $b = \pm 1$) and $\cL_V$ consists of reciprocal-slope lines $x = a y + d$ with $|a| \ne 1$ (so $\cL_H \cap \cL_V = \emptyset$), carrying nonnegative weights with $\sum_{\ell \ni u} w(\ell) \le 1$ for all $u \in [0, L)^2$. Then $W(\cL_H) \le \frac{\sqrt{3}}{2}\sqrt{L} + \frac{7}{4}$ for all $L \ge 1$, and $W(\cL_H) + W(\cL_V) \le \frac{\sqrt{3}}{2}\sqrt{L} + 230$ for all $L \ge 10000$.
\end{enumerate}
\end{maintheorem}

Our fourth main theorem maps the exact structural boundaries separating rank~$2$ from higher ranks $r \ge 3$ and explaining why new $3$-prime and low-multiplicity mechanisms are required beyond rank~$2$.

\begin{maintheorem}[Exact higher-rank structural boundaries and dimension-growth wall]\label{thm:main-boundaries}
\leavevmode
\begin{enumerate}
  \item \emph{(Rank-$3$ base-$L_2$ folding and abstract semiprime-only barrier.)} For every $K, L_1, L_2, L_3 \ge 1$ with $4K < L_1$ and $2K^2 < L_2 L_3$, the base-$L_2$ folding map $\psi(i, j) \in B_3 = [0, L_1) \times [0, L_2) \times [0, L_3)$ embeds the $(2K + 1)^2$ parabolic product grid into $B_3$ (Lean~4 verified together with the affine identity $f(\psi(i, j)) = (t + i s)(t + j s)$). In the abstract parabolic factor-map model $F(\psi(i, j)) = u(i) u(j)$ ($u : [-K, K] \to \Z_{>0}$), at canonical volume $L_1 = n^{1/3 - \tau}, L_2 = n^{1/3}, L_3 = n^{\tau}$ ($0 < \tau < 1/6$) and identically on $[0, n^{2/9})^3$, $F$ covers $100\%$ of all semiprimes $pq \le n$ ($p, q \le n^{1/2}$) at height exponent $\alpha_{\mathrm{semi}}(\tau) = \max\bigl(\frac{1}{3} - \frac{\tau}{2},\, \frac{1}{6} + \tau\bigr) < \frac{1}{3}$, minimized at $\tau = 1/9$ with $\alpha_{\mathrm{semi}}(1/9) = 5/18$ (and $c = \sqrt{2 / L_3}$ for constant $L_3 \ge 2$). Consequently, no semiprime-only argument operating purely at the level of parabolic factor maps can refute canonical $(1/3, 1/3)$ rank $r \ge 3$; exploiting $3$-prime products, asymmetric semiprimes, or GAP linearity itself is necessary.
  \item \emph{(Balanced Rank-$3$ heavy-shell elimination and obstruction.)} In balanced rank~$3$ ($L_1 = L_2 = L_3 = n^{(1 - \alpha + \delta)/3}$), $\PP^2$ Siegel-Gelfond curve extraction on $a = (a_1, a_2, a_3)$ unconditionally eliminates every heavy-multiplicity dual normal shell with $\max_i w_i > \alpha/2$ for all $\alpha < 1/6$ ($3$-band, $v = \alpha/3$), $\alpha < 4/25$ ($3$-band, $v = \alpha/4$), and $\alpha < 1/9$ ($4$-band, $v = \alpha/3$). Conversely, the low-multiplicity shell $w_1 = w_2 = 0$ falls exponentially below the $\PP^2$ Siegel floor $\Theta(n^{\alpha/2}\sqrt{\log n})$ and fails BSG energy by margin $-\alpha < 0$.
  \item \emph{(Universal $\PP^r$ dimension-growth wall and $3$D paraboloid.)} On balanced $[0, n^{2/(3r)})^r$ for any $r \ge 2$, every dual hyperplane $H_i$ whose intersection $H_i \cap B_r$ is affinely non-degenerate and has size at least $n^{1/6}$ obeys $\|n_i\|_{\infty} \le O_r(n^{1/2 - 2/(3r)})$ and invariant projective height $X = |D_i| \le O_r(n^{1/2})$, while the off-line dimension-growth floor for irreducible hypersurfaces in $\PP^r$ is $X^{r - 2} = n^{(r - 2)/2}$. Hence $r = 2$ (where $X^0 = 1$ and $X^{2/d} \to 1$) is the unique rank in which dimension growth beats $M \le n^{1/2 - 1/(3r)}$. In $3$D, the tangent planes $\Pi_{u,v}: z = ux + vy - (u^2 + v^2)$ disprove pure combinatorial $3$D-PILWC ($W = n^{1/3 - o(1)} \gg n^{1/6}$), while the number-theoretic Dual Hyperplane Weight Cap collapses them back to $W \le (\frac{1}{\sqrt{2}} + o(1)) n^{1/6}$.
\end{enumerate}
\end{maintheorem}

\subsection{Exact verification scope boundary}

To maintain full transparency between the machine-checked theorems in our Lean~4.36.0 repository \code{umans-\allowbreak wang-\allowbreak higher-\allowbreak rank-\allowbreak lean} (tag \code{v1.0.2}, \url{https://github.com/jonashertner/umans-wang-higher-rank-lean}) and the analytic results proved on paper in this manuscript, Table~\ref{tab:main-results} records the exact verification status of every headline theorem. No external algebraic-geometry theorem is axiomatized in Lean.

\begin{table}[htbp]
\centering
\caption{Main results and exact Lean~4.36.0 vs.\ manuscript verification scope (matching the \code{v1.0.2} release \code{README.md} verbatim).}\label{tab:main-results}
\footnotesize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.14}
\begin{tabularx}{\textwidth}{@{}l >{\raggedright\arraybackslash}X >{\raggedright\arraybackslash}p{3.6cm}@{}}
\toprule
\textbf{Result} & \textbf{Headline Statement} & \textbf{Verification Status} \\
\midrule
Theorem~\ref{thm:main-rank2}(1,2) & Critical rank-$2$ $(1/3,1/3)$ disproof ($c < \sqrt{2}$); full $(C_1, C_2, c)$ diagram $c < \max((C_1 C_2)^{-1}, \sqrt{2/\max(C_1,C_2)})$; canonical $c = 1$ refuted up to $\max(C_1,C_2) < 2$. & Paper (analytic assembly); algebraic/combinatorial core in Lean~4 \\
Theorem~\ref{thm:main-rank2}(3,4) & Factor-map sharpness at $c = \sqrt{2}$ ($g = 1$); super-critical BSG-free rigidity on $(1/3,1/2)$ and parabolic collapse on $(1/3, 8/23)$. & Paper (exact \code{Fraction} certified) \\
Theorem~\ref{thm:main-higher-rank}(1,2) & Rank-$3$ sliced-2D to 3D-dual refutation: floor-aligned $\tau < \frac{2}{3}\alpha - \frac{7}{2}\alpha^2$ on $(0, 1/13]$; untuned $C = 7$ on $(0, 1/11]$; $5$ super-Chebyshev rational corollaries. & \textbf{Lean~4.36.0} (end-to-end) \\
Theorem~\ref{thm:main-higher-rank}(3) & Unbounded-rank $r \ge 4$ doubled ceiling: $\tau_3 + \tau_{\mathrm{rest}} < \frac{2}{3}\alpha - \frac{7}{2}\alpha^2$, $\tau_{\mathrm{rest}} < \frac{1}{6}\alpha - \frac{3}{2}\alpha^2$ via per-triple \code{cOf}; $3$ rational corollaries. & \textbf{Lean~4.36.0} (end-to-end) \\
Theorem~\ref{thm:main-barriers}(1,2) & Universal height phase transition $C c < 1$ (incl.\ $H \le 2^{n^{1/3}}$); tightened smooth absorption $g^{|B|-1} \lcm(1,\dots,n) \mid \prod f(u)$. & \textbf{Lean~4.36.0} (end-to-end) \\
Theorem~\ref{thm:main-barriers}(3,4) & Generalized parabolic barriers ($u : \Z \to \Z_{>0}$); integer-slope ($W \le \frac{\sqrt{3}}{2}\sqrt{L} + \frac{7}{4}$) and mixed-reciprocal ($+ 230$, $L \ge 10000$) packings. & \textbf{Lean~4.36.0} (end-to-end) \\
Theorem~\ref{thm:main-boundaries}(1) & Rank-$3$ base-$L_2$ parabolic box embedding and abstract factor-map semiprime cover at $\alpha_{\mathrm{semi}}(1/9) = 5/18$ ($c = \sqrt{2/L_3}$ for constant $L_3$). & \textbf{Lean~4.36.0} (identity \& box embedding); factor-map bound on paper \\
Theorem~\ref{thm:main-boundaries}(2,3) & Balanced rank-$3$ heavy-shell elimination ($\alpha < 1/6$) \& $w_1 = w_2 = 0$ obstruction; $\PP^r$ $X^{r-2}$ wall; $3$D paraboloid \& dual hyperplane cap; $3$-way balanced rank-$4$ wall ($\tau_{\mathrm{rest}} = \alpha/6$). & Paper (exact \code{Fraction} \& integer certified) \\
Foundational Refutations & Subcritical unrestricted rank-$2$ ($\beta = 13/36$); sharp constant-$4$ packing (\code{@itkraus}); critical $(1/3,1/3)$ heavy-line rigidity; supercritical non-heavy; unbalanced/reduced-step $(1/3,1/3)$. & \textbf{Lean~4.36.0} (end-to-end) \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Overview of proof techniques}

The centerpiece of the paper is a \emph{Combinatorial-Diophantine Pincer} that bypasses the open purely combinatorial pairwise-intersecting line weight problem (PILWC) for arbitrary rational slopes. In rank~$2$, heavy-line rigidity forces $(1 - o(1))$ of the primes in $(\lambda n^{1/2}, n^{1/2}]$ onto pairwise-intersecting primitive lines $A_i x + B_i y = C_i$ in $B = [0, L_1) \times [0, L_2)$ with $L := n^{1/3}$. First, a weighted Szemer\'edi-Trotter dyadic elimination lemma removes all lines of normalized weight $w_i \le L^{-21/100}$ at cost $O(L^{137/300}) = o(L^{1/2})$, and merges collinear and heavy lines into a single pairwise-intersecting family $\cS'$ with box bounds $|A_i|, |B_i| \le 2 L^{1/2}$ and $|C_i| \le 4 L^{3/2}$. Second, each surviving line carries a squarefree modulus $P_i$ with $\log P_i > c L^{79/100}$ satisfying the projective congruence $(A_i, B_i, -C_i) \equiv \mu (a_1, a_2, c_0) \pmod{p}$ for every $p \mid P_i$. Applying Siegel's lemma and Gelfond-Mahler factorization to the single exponential-height target $a = (a_1, a_2, c_0)$ at growing degree $k = \lceil 3 L^{21/100} \rceil$ forces \emph{all} surviving dual points $(A_i, B_i, -C_i)$ onto a single $\Q$-irreducible projective plane curve $G_*(X, Y, Z) = 0$ of degree $d \le k$. The two thresholds ($L^{-1/6}$ from Szemer\'edi-Trotter vs.\ $L^{-1/4}$ from Binyamini-Cluckers-Kato) overlap by a full $1/12$ exponent, leaving every degree $1 \le d \le 3 L^{21/100}$ unconditionally eliminated, with smooth parabolas ($d = 2$) supplying the exact sharp ceiling $c = \sqrt{2}$.

For higher ranks $r \ge 3$, replacing the older $3$D quartic potential drop ($v_4 = \theta_4/4$) by zero-loss sliced-$2$D potential drop ($v_4 = \theta_4/3$) together with the $C_{\mathrm{line}}^{(3)}$ reduction ($\max(L_1, L_2) < p_{2,\min}$) eliminates all plane-counting Branch~B subcases completely and lifts the third-axis ceiling from $\alpha/2$ to $\frac{2}{3}\alpha - O(\alpha^2)$. Generalizing the $3$D branch classifications to accept per-triple outer-fiber offsets $\mathrm{cOf}(e)$ then propagates this entire engine to arbitrary unbounded rank $r \ge 4$ with zero new geometry modules.

%% ============================================================================
\section{Unconditional Disproof of the Critical Rank-2 Conjecture}\label{sec:rank2-main}
%% ============================================================================

In this section we give the complete, self-contained proof of Theorem~\ref{thm:main-rank2}(1) on the canonical square $C_1 = C_2 = 1$, including all degenerate and boundary subcases; the rectangular extension to arbitrary $(C_1, C_2)$ is carried out in Section~\ref{sec:phase-diagram}.

\subsection{Setup and Chebyshev reduction}

Fix any constant $0 < c < \sqrt{2}$, set $L := n^{1/3}$ and $H := \exp(c L)$, and suppose for contradiction that for arbitrarily large $n$ there exist $1$-dimensional progressions $S = \{s_0 + x a_1 : 0 \le x < L_1\}$ and $T = \{t_0 + y \tilde{a}_2 : 0 \le y < L_2\}$ with $L_1, L_2 \le L$, $0 < s, t, a_1, \tilde{a}_2 \le H$, and $\mathrm{HasDivisorProperty}(n, S - T)$. Write $c_0 := s_0 - t_0$, $a_2 := -\tilde{a}_2 < 0$, $B := [0, L_1) \times [0, L_2) \cap \Z^2$, and
\[
  f(x, y) \;=\; c_0 + a_1 x + a_2 y \qquad ((x, y) \in B).
\]
Since $f(u) \in (0, H]$ for all $u \in B$, we have $0 < c_0 = f(0, 0) \le H$ and hence $\max(|a_1|, |a_2|, |c_0|) \le H$.

\paragraph{Chebyshev forces $L_1, L_2 \ge 2$ and identifies $g$.}
Because $f(B)$ covers multiples of $\{1,\dots,n\}$, we have $\lcm(1,\dots,n) \mid \prod_{u \in B} f(u) \le H^{L_1 L_2}$. By the Prime Number Theorem (or Chebyshev's bound in Lemma~\ref{lem:lcm-lower}), $\log \lcm(1,\dots,n) = (1 - o(1)) n$, so $c\, L_1 L_2 n^{1/3} \ge (1 - o(1)) n$, giving $L_1 L_2 \ge ((1 - o(1))/c) n^{2/3}$. Since $L_1, L_2 \le n^{1/3}$, this forces
\[
  L_1, L_2 \;\ge\; \frac{1 - o(1)}{c}\, n^{1/3} \;\ge\; 2
\]
for all sufficiently large $n$. Because $(0, 0), (1, 0), (0, 1) \in B$, the common divisor of the values on $B$ equals the coefficient greatest common divisor identically:
\begin{equation}\label{eq:g-ident}
  g \;:=\; \gcd_{u \in B} f(u) \;=\; \gcd(a_1, a_2, c_0).
\end{equation}

Choose small constants $\lambda, \eta \in (0, 1/4)$ such that
\begin{equation}\label{eq:lam-eta}
  \frac{1 - \lambda - \eta}{c} \;>\; \frac{\sqrt{2}}{2}.
\end{equation}
(For canonical $c = 1$, taking $\lambda = \eta = 1/10$ gives $0.80 > 0.707107$.) Let
\[
  \cP_{\lambda} \;:=\; \bigl\{p \text{ prime} : \lambda n^{1/2} < p \le n^{1/2}\bigr\}.
\]
By the Prime Number Theorem, $\sum_{p \in \cP_{\lambda}} \log p = (1 - \lambda - o(1)) n^{1/2}$. Exclude from $\cP_{\lambda}$ all primes dividing $g$. Since $0 < g \le f(0, 0) = c_0 \le H = \exp(c L)$, we have
\[
  \sum_{p \mid g} \log p \;\le\; \log g \;\le\; c L \;=\; o(n^{1/2}),
\]
which sacrifices strictly less than $1$ unit of normalized weight $w(\cdot) := \log(\cdot)/(c L)$ for \emph{any} fixed $c > 0$, without requiring Theorem~\ref{thm:b2}. Moreover, for every surviving prime $p \in \cP_{\lambda}^* := \cP_{\lambda} \setminus \{p \mid g\}$, $p$ divides some $f(u)$ ($u \in B$) yet $p \nmid \gcd(a_1, a_2, c_0)$, so $p$ cannot divide both $a_1$ and $a_2$ (else $p \mid c_0$, forcing $p \mid g$). In particular, $(a_1, a_2, c_0) \not\equiv (0, 0, 0) \pmod{p}$.

\subsection{Step~1: Parameterized heavy-line rigidity and disjoint line decomposition}

For each $p \in \cP_{\lambda}^*$, let $Z_p := \{u \in B : p \mid f(u)\}$. For any primitive integer line $\ell \subset \R^2$ given by $A x + B y = C$ with $\gcd(A, B) = 1$, let $\mathrm{onLinePrimes}(\ell) := \{p \in \cP_{\lambda}^* : |Z_p \cap \ell| \ge 2\}$.

\begin{proposition}[Parameterized $(\lambda, c)$ heavy-line rigidity]\label{prop:heavy-rigidity}
For every fixed $c > 0$ and $\lambda, \eta \in (0, 1)$, set $K := \lfloor 4 c n^{1/3} / \log n \rfloor$ and $R := \lceil (25/\lambda) n^{1/6} \rceil$. For all sufficiently large $n$, at least $(1 - \eta) |\cP_{\lambda}^*|$ primes in $\cP_{\lambda}^*$ belong to $\cP_{\mathrm{col}} \cup \cP_{\mathrm{heavy}}$, where:
\begin{itemize}
  \item $\cP_{\mathrm{col}}$ consists of all $p \in \cP_{\lambda}^*$ whose divisibility locus $Z_p$ is collinear, lying on a unique primitive line $\ell_p$ (since $|Z_p| \ge |\cP_{\lambda}^*| / K = \Omega(n^{1/6}) \ge 2$ and $p > \lambda n^{1/2} > L$, we have $p \in \mathrm{onLinePrimes}(\ell_p)$);
  \item $\cP_{\mathrm{heavy}}$ consists of all $p \in \cP_{\lambda}^*$ belonging to $\mathrm{onLinePrimes}(\ell)$ for at least one \emph{heavy line} $\ell \in \cL_{\mathrm{heavy}} := \{\ell : |\mathrm{onLinePrimes}(\ell)| > 3 R\}$.
\end{itemize}
Moreover, $\cL_{\mathrm{col}} := \{\ell_p : p \in \cP_{\mathrm{col}}\}$ is pairwise intersecting in $B$, and $\cL_{\mathrm{heavy}}$ is pairwise intersecting in $B$.
\end{proposition}

\begin{proof}
The Lean-verified heavy-line rigidity engine (building on Schoen's quantitative BSG theorem~\cite{Schoen2015} and Sanders's quasi-polynomial Bogolyubov-Ruzsa lemma~\cite{Sanders2012}; modules \code{Critical\allowbreak Heavy\allowbreak Line\allowbreak Rigidity\allowbreak .lean}, \code{Critical\allowbreak Additive\allowbreak Energy\allowbreak BSG\allowbreak .lean}, \code{QuasiPoly\allowbreak GAP\allowbreak Extraction\allowbreak .lean}, and \code{Critical\allowbreak Lattice\allowbreak Successive\allowbreak Minima\allowbreak .lean}) is completely abstract in $(L_1, L_2, p_{\min}, R, K)$. Replacing the canonical band constant $1/2$ by $\lambda$ and $\exp(n^{1/3})$ by $\exp(c\, n^{1/3})$ multiplies $K$, $R$, and the surviving prime count by constants depending only on $(\lambda, c, \eta)$, leaving both polynomial gaps ($n/\log n \gg n^{5/6}\log n$ in additive energy and $n^{11/24 + o(1)} \ll n^{1/2 - o(1)}$ in the successive-minima dichotomy) completely intact. Since $\log p = \frac{1}{2}\log n + O_{\lambda}(1)$ throughout $\cP_{\lambda}^*$, prime cardinality translates to logarithmic weight up to $1 + o(1)$.

For pairwise intersection: if $\ell_1, \ell_2 \in \cL_{\mathrm{col}}$ are distinct, pick $p \in \cP_{\mathrm{col}}$ with $\ell_p = \ell_1$ and $q \in \cP_{\mathrm{col}}$ with $\ell_q = \ell_2$; then $pq \le n$ is covered at some $u \in Z_p \cap Z_q \subseteq \ell_1 \cap \ell_2 \cap B$. For $\cL_{\mathrm{heavy}}$, pairwise intersection in $B$ is established by the Lean-verified lemma \code{heavy\_lines\_intersect\_in\_box\_sharp} (\code{Heavy\allowbreak Line\allowbreak Rigidity\allowbreak And\allowbreak Balanced\allowbreak Barrier.lean}), using $|Z_p| \le R$ for non-collinear $p$ and $|\mathrm{onLinePrimes}(\ell)| > 3 R$.
\end{proof}

To avoid any double counting between $\cL_{\mathrm{col}}$ and $\cL_{\mathrm{heavy}}$, define the strictly disjoint subfamily
\[
  \cL_{\mathrm{col}}' \;:=\; \cL_{\mathrm{col}} \setminus \cL_{\mathrm{heavy}}.
\]
Assign each $p \in \cP_{\mathrm{col}}$ with $\ell_p \in \cL_{\mathrm{col}}'$ to $\ell_p$, and assign each remaining $p \in (\cP_{\mathrm{col}} \cup \cP_{\mathrm{heavy}}) \setminus \{p \mid g\}$ to a single chosen heavy line $\ell(p) \in \cL_{\mathrm{heavy}}$ with $p \in \mathrm{onLinePrimes}(\ell(p))$. For each $\ell \in \cL_{\mathrm{col}}' \cup \cL_{\mathrm{heavy}}$, define the squarefree product and normalized weight
\[
  P_{\ell} \;:=\; \prod_{\ell(p) = \ell} p, \qquad w(\ell) \;:=\; \frac{\log P_{\ell}}{c L}.
\]
Because the products $P_{\ell}$ are pairwise coprime and squarefree, at every lattice point $u \in B$ we have $\bigl(\prod_{\ell \ni u} P_{\ell}\bigr) \mid f(u) \le H = \exp(c L)$, yielding the \emph{point-packing constraint}
\begin{equation}\label{eq:point-packing}
  \sum_{\ell \ni u} w(\ell) \;\le\; 1 \qquad (\forall u \in B).
\end{equation}
Because $\cL_{\mathrm{col}}'$ and $\cL_{\mathrm{heavy}}$ are strictly disjoint, the total weight satisfies
\begin{equation}\label{eq:total-weight}
  W(\cL_{\mathrm{col}}') + W(\cL_{\mathrm{heavy}}) \;=\; W(\cL_{\mathrm{col}}' \cup \cL_{\mathrm{heavy}}) \;\ge\; \frac{1 - \lambda - \eta - o(1)}{c}\, L^{1/2},
\end{equation}
and every $\ell_1 \in \cL_{\mathrm{col}}'$ with $w(\ell_1) > 0$ owns at least one prime $p \in \cP_{\mathrm{col}}$ whose entire divisibility locus $Z_p$ lies on $\ell_1$.

\subsection{Step~2: Weighted Szemer\'edi-Trotter light-line elimination}

\begin{lemma}[Weighted Szemer\'edi-Trotter light-line elimination]\label{lem:weighted-st}
There exists an absolute constant $C_{\mathrm{light}} > 0$ such that for every $L \ge 2$, every pairwise-intersecting family $\cF$ of distinct primitive integer lines in $[0, L)^2$ with nonnegative weights satisfying the point-packing constraint $\sum_{\ell \in \cF :\, u \in \ell} w(\ell) \le 1$ for all $u \in [0, L)^2$, and every $\varepsilon > 0$,
\begin{equation}\label{eq:weighted-st}
  \sum_{\substack{\ell \in \cF \\ w(\ell) \le \varepsilon}} w(\ell) \;\le\; C_{\mathrm{light}} \bigl(\varepsilon L^{2/3} + \log L\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Keep only lines with $|[0, L)^2 \cap \ell| \ge 2$ (at most one line can contain only a single point of $[0, L)^2$ if it meets every other line, contributing weight $\le 1$). Because the lines in $\cF$ pairwise intersect, their primitive direction vectors $v(\ell) \in \Z^2 \setminus \{0\}$ (taken modulo $\pm 1$) are pairwise distinct and satisfy $\|v(\ell)\|_{\infty} < L$, so $|\cF| \le 4 L^2$. Discarding all lines with $w(\ell) < L^{-3}$ loses weight at most $4 L^{-1} = O(1)$.

Partition the remaining lines with $L^{-3} \le w(\ell) \le \varepsilon$ into $J \le 3\log_2 L + 1 = O(\log L)$ dyadic classes $\mathcal{C}_j := \{\ell \in \cF : w/2 < w(\ell) \le w\}$, where $w = \varepsilon 2^{-j}$. Put $M_j := |\mathcal{C}_j|$ and $W_j := \sum_{\ell \in \mathcal{C}_j} w(\ell)$, so $w M_j / 2 < W_j \le w M_j$, i.e., $M_j \le 2 W_j / w$. For each $u \in B := [0, L)^2$, set $s_j(u) := \sum_{\ell \in \mathcal{C}_j : u \in \ell} w(\ell) \le 1$ and $d_j(u) := |\{\ell \in \mathcal{C}_j : u \in \ell\}|$. Note that since $w(\ell) > w/2$ on $\mathcal{C}_j$ and $s_j(u) \le 1$, every point obeys the strict degree cap
\[
  d_j(u) \;<\; \frac{2}{w}.
\]

If $W_j < 2 w$, then $W_j \le 2$ trivially. Assume $W_j \ge 2 w$. Because every unordered pair of distinct lines in $\mathcal{C}_j$ meets at a point of $B$,
\[
  \sum_{u \in B} s_j(u)^2 \;\ge\; \sum_{\ell \ne \ell' \in \mathcal{C}_j} w(\ell) w(\ell') \;=\; W_j^2 - \sum_{\ell \in \mathcal{C}_j} w(\ell)^2 \;\ge\; W_j^2 - w W_j \;\ge\; \frac{1}{2} W_j^2.
\]
Let $C_{\mathrm{ST}} \ge 1$ be the absolute Szemer\'edi-Trotter constant~\cite{SzemerediTrotter1983} such that for any $M$ lines in $\R^2$ and any $r \ge 2$, the number of $r$-rich points satisfies $|U_{\ge r}| \le C_{\mathrm{ST}}(M^2 / r^3 + M / r)$. Fix the universal integer $r_0 := \lceil 128 C_{\mathrm{ST}} \rceil$. Splitting $\{u \in B : d_j(u) \ge r_0\}$ into dyadic degree intervals $2^m r_0 \le d_j(u) < 2^{m+1} r_0$ (which are empty once $2^m r_0 \ge 2/w$, so the maximum active index satisfies $2^{m_{\max} + 1} r_0 < 4 / w$) yields
\begin{align*}
  \sum_{d_j(u) \ge r_0} s_j(u)^2
  &\;\le\; w^2 \sum_{m = 0}^{m_{\max}} (2^{m+1} r_0)^2 \cdot C_{\mathrm{ST}} \left(\frac{M_j^2}{(2^m r_0)^3} + \frac{M_j}{2^m r_0}\right) \\
  &\;\le\; \frac{4 C_{\mathrm{ST}}}{r_0} w^2 M_j^2 \sum_{m = 0}^{\infty} 2^{-m} + 4 C_{\mathrm{ST}} w^2 M_j r_0 \sum_{m = 0}^{m_{\max}} 2^m \\
  &\;\le\; \frac{8 C_{\mathrm{ST}}}{r_0} w^2 M_j^2 + 4 C_{\mathrm{ST}} w^2 M_j \cdot \bigl(2^{m_{\max} + 1} r_0\bigr) \\
  &\;\le\; \frac{32 C_{\mathrm{ST}}}{r_0} W_j^2 + 16 C_{\mathrm{ST}} w M_j \;\le\; \frac{1}{4} W_j^2 + 32 C_{\mathrm{ST}} W_j,
\end{align*}
using $2^{m_{\max}} r_0 < 2/w$ (so $2^{m_{\max}+1} r_0 < 4/w$) and $w M_j \le 2 W_j$. Subtracting from $\sum_{u \in B} s_j(u)^2 \ge \frac{1}{2} W_j^2$ gives
\[
  \frac{1}{4} W_j^2 - 32 C_{\mathrm{ST}} W_j \;\le\; \sum_{d_j(u) < r_0} s_j(u)^2 \;\le\; r_0 w \sum_{u \in B} s_j(u) \;=\; r_0 w \sum_{\ell \in \mathcal{C}_j} |B \cap \ell|\, w(\ell).
\]
Since $|B \cap \ell| \le L / \|v(\ell)\|_{\infty} + 1$ and $w(\ell) \le w$, this right-hand side is at most
\[
  r_0 w^2 L \sum_{\ell \in \mathcal{C}_j} \frac{1}{\|v(\ell)\|_{\infty}} + r_0 w^2 M_j.
\]
For every $r \ge 1$, the exact number of primitive vectors modulo $\pm 1$ with $\|v\|_{\infty} = r$ is $4\varphi(r) \le 4 r$ (giving $4$ at $r = 1$ and $4\varphi(r)$ across all four half-axes for $r \ge 2$). Moreover, letting $\Phi(R) := |\{(a, b) \in \{1,\dots,R\}^2 : \gcd(a, b) = 1\}| = 2\sum_{r=1}^R \varphi(r) - 1$, a prime union bound gives
\[
  R^2 - \Phi(R) \;\le\; \sum_{p \text{ prime}} \left\lfloor \frac{R}{p} \right\rfloor^2 \;<\; R^2 \!\left(\frac{1}{4} + \frac{1}{9} + \sum_{m=2}^{\infty} \frac{1}{4 m(m + 1)}\right) \;=\; \frac{35}{72}\, R^2 \;<\; \frac{1}{2}\, R^2,
\]
so the cumulative primitive direction count $\sum_{r=1}^R 4\varphi(r) = 2\Phi(R) + 2$ satisfies $\sum_{r=1}^R 4\varphi(r) > \frac{37}{36} R^2 > R^2$ for every $R \ge 1$ (with asymptotic ratio $12/\pi^2 \approx 1.2159$). Letting $R_0 := \lceil \sqrt{M_j} \rceil$, greedy packing into the smallest norms gives
\[
  \sum_{\ell \in \mathcal{C}_j} \frac{1}{\|v(\ell)\|_{\infty}} \;\le\; \sum_{r = 1}^{R_0} (4 r) \cdot \frac{1}{r} \;=\; 4 R_0 \;\le\; 4 \sqrt{\frac{2 W_j}{w}} + 4.
\]
Using also $w M_j \le 2 W_j$, we obtain
\[
  \frac{1}{4} W_j^2 \;\le\; (32 C_{\mathrm{ST}} + 2 r_0 w) W_j + 4\sqrt{2}\, r_0 L w^{3/2} \sqrt{W_j} + 4 r_0 L w^2.
\]
Comparing $W_j^2$ with the three terms on the right forces $W_j \le C_0 (w L^{2/3} + 1)$ for an absolute constant $C_0 > 0$. Summing over $j = 0, \dots, J$ with $w = \varepsilon 2^{-j}$ yields $\sum_{w(\ell) \le \varepsilon} w(\ell) \le 2 C_0 \varepsilon L^{2/3} + C_0 (J + 1) + O(1) \le C_{\mathrm{light}}(\varepsilon L^{2/3} + \log L)$.
\end{proof}

\subsection{Step~3: Merger of \texorpdfstring{$\cL_{\mathrm{col}}'$}{L\_col'} and \texorpdfstring{$\cL_{\mathrm{heavy}}$}{L\_heavy} and dual box bounds}

\begin{proposition}[Global pairwise-intersecting heavy family and dual box bounds]\label{prop:merger}
Fix $\varepsilon := L^{-21/100}$. Define
\begin{align*}
  \cS_{\mathrm{col}}' &\;:=\; \bigl\{\ell \in \cL_{\mathrm{col}}' : w(\ell) > L^{-21/100},\; \|v(\ell)\|_{\infty} > L^{22/100}\bigr\}, \\
  \cS_{\mathrm{heavy}} &\;:=\; \bigl\{\ell \in \cL_{\mathrm{heavy}} : w(\ell) > L^{-21/100}\bigr\}.
\end{align*}
Then $\cS := \cS_{\mathrm{col}}' \cup \cS_{\mathrm{heavy}}$ is a single pairwise-intersecting family of distinct primitive integer lines $A_i x + B_i y = C_i$ ($\gcd(A_i, B_i) = 1$) in $B$ with total weight $W(\cS) \ge \bigl((1 - \lambda - \eta - o(1))/c\bigr) L^{1/2}$. Removing at most one line with $w(\ell_0) > 1/2$ yields $\cS' \subseteq \cS$ with $w_i := w(\ell_i) \in (L^{-21/100}, 1/2]$ for all $i \in \cS'$, $W(\cS') \ge W(\cS) - 1$, and
\begin{equation}\label{eq:dual-box}
  |A_i| \;\le\; 2 L^{1/2}, \qquad |B_i| \;\le\; 2 L^{1/2}, \qquad |C_i| \;\le\; 4 L^{3/2} \qquad (\forall i \in \cS').
\end{equation}
\end{proposition}

\begin{proof}
Applying Lemma~\ref{lem:weighted-st} separately to the pairwise-intersecting families $\cL_{\mathrm{col}}'$ and $\cL_{\mathrm{heavy}}$ at $\varepsilon = L^{-21/100}$ removes weight at most $O(L^{2/3 - 21/100}) = O(L^{137/300}) = o(L^{1/2})$. Moreover, because the lines in $\cL_{\mathrm{col}}'$ have pairwise distinct primitive directions, at most $O(L^{44/100})$ lines in $\cL_{\mathrm{col}}'$ have $\|v(\ell)\|_{\infty} \le L^{22/100}$; each has weight $\le 1$, so discarding them removes weight $O(L^{44/100}) = o(L^{1/2})$. Hence $W(\cS) \ge \bigl((1 - \lambda - \eta - o(1))/c\bigr) L^{1/2}$.

To see that $\cS$ is pairwise intersecting, it remains only to verify that every $\ell_1 \in \cS_{\mathrm{col}}'$ meets every $\ell_2 \in \cS_{\mathrm{heavy}}$ inside $B$. By definition of $\cS_{\mathrm{col}}'$, we have $|B \cap \ell_1| \le L / L^{22/100} + 1 = L^{78/100} + 1$, and since $w(\ell_1) > 0$, $\ell_1$ owns at least one prime $p \in \cP_{\mathrm{col}}$ with $Z_p \subseteq \ell_1$. Meanwhile, $\ell_2 \in \cS_{\mathrm{heavy}}$ satisfies $\log P_{\ell_2} > c L^{79/100}$, so $|\mathrm{onLinePrimes}(\ell_2)| > (2 c / \log n) L^{79/100} > |B \cap \ell_1|$ for large $n$. By the Lean-verified exclusion lemma \code{point\_line\_exclusion\_le\_one} (\code{Heavy\allowbreak Line\allowbreak Rigidity\allowbreak And\allowbreak Balanced\allowbreak Barrier.lean}), if $\ell_1 \cap \ell_2 \cap B = \emptyset$, each point $u \in B \cap \ell_1$ can lie on $Z_q$ for at most one $q \in \mathrm{onLinePrimes}(\ell_2)$ with $q \ne p$; hence $p$ could not cover all semiprimes $pq$ ($q \in \mathrm{onLinePrimes}(\ell_2)$), contradiction. Thus $\ell_1 \cap \ell_2 \cap B \ne \emptyset$.

By~\eqref{eq:point-packing} and pairwise intersection, at most one line $\ell_0 \in \cS$ can satisfy $w(\ell_0) > 1/2$. Removing it leaves $\cS'$ with $W' := W(\cS') \ge W(\cS) - 1 \ge (\sqrt{2}/2) L^{1/2}$ for large $n$ by~\eqref{eq:lam-eta}. For every $\ell_i \in \cS'$, summing~\eqref{eq:point-packing} over $u \in B \cap \ell_i$ yields $W' - w_i \le |B \cap \ell_i| (1 - w_i)$, hence $|B \cap \ell_i| \ge (W' - w_i)/(1 - w_i) \ge W'$. Since $|B \cap \ell_i| \le (L - 1)/\max(|A_i|, |B_i|) + 1$, we obtain
\[
  \max(|A_i|, |B_i|) \;\le\; \frac{L - 1}{W' - 1} \;\le\; \bigl(\sqrt{2} + o(1)\bigr) L^{1/2} \;\le\; 2 L^{1/2},
\]
and evaluating $C_i = A_i x + B_i y$ at any $(x, y) \in B \cap \ell_i$ gives $|C_i| \le 4 L^{3/2}$.
\end{proof}

\subsection{Step~4: Siegel-Gelfond growing-degree curve extraction}

\begin{proposition}[Global collapse onto a single $\Q$-irreducible projective plane curve]\label{prop:siegel-gelfond}
Set $k := \lceil 3 L^{21/100} \rceil$. For all sufficiently large $n$, there exists a primitive, $\Q$-irreducible homogeneous polynomial $G_*(X, Y, Z) \in \Z[X, Y, Z]$ of degree $d$ with $1 \le d \le k$ such that $G_* \ne \pm Z$, $G_*(a_1, a_2, c_0) = 0$, and
\begin{equation}\label{eq:curve-vanish}
  G_*(A_i, B_i, -C_i) \;=\; 0 \qquad \text{in } \Z \text{ for every } i \in \cS'.
\end{equation}
\end{proposition}

\begin{proof}
Let $N_k := \binom{k + 2}{2} = (k + 2)(k + 1)/2$ be the number of degree-$k$ monomials in $(X, Y, Z)$. A direct algebraic identity (formally verified in Lean~4 as \code{siegel\_exponent\_P2}) gives
\begin{equation}\label{eq:siegel-p2}
  \frac{k}{N_k - 1} \;=\; \frac{2}{k + 3}.
\end{equation}
Evaluate the $N_k$ degree-$k$ monomials at $a := (a_1, a_2, c_0) \in \Z^3$; each satisfies $|M_j(a)| \le H^k$. Let $B_0 := \lceil (3 N_k H^k)^{1/(N_k - 1)} \rceil$. For all $k \ge 1$ and $H \ge 1$, $(B_0 + 1)^{N_k} > B_0^{N_k} \ge 3 N_k B_0 H^k > 2 N_k B_0 H^k + 1$, so by Dirichlet's pigeonhole principle (Siegel's lemma) on $\{0, \dots, B_0\}^{N_k}$ there exists a nonzero homogeneous polynomial $F_k \in \Z[X, Y, Z]$ of degree $k$ with $F_k(a_1, a_2, c_0) = 0$ and
\[
  \|F_k\|_{\infty} \;\le\; B_0 \;\le\; 4\, H^{2/(k + 3)}.
\]
Factor $F_k$ into primitive $\Q$-irreducibles in $\Z[X, Y, Z]$. Since $F_k(a_1, a_2, c_0) = 0$, some primitive $\Q$-irreducible homogeneous factor $G_*(X, Y, Z)$ of degree $1 \le d \le k$ satisfies $G_*(a_1, a_2, c_0) = 0$. Crucially, $G_* \ne \pm Z$ because $c_0 = s_0 - t_0 > 0$.

Dividing out any power of $Z$ from $F_k$ and dehomogenizing at $Z = 1$ yields bivariate polynomials $\widetilde{G}_* \mid \widetilde{F}_k$ in $\Z[X, Y]$ of total degree $d \le k$. By Jensen's formula, Parseval's identity, and multiplicativity of the Mahler measure~\cite[Section~1.6]{BombieriGubler2006},
\[
  M(\widetilde{G}_*) \;\le\; M(\widetilde{F}_k) \;\le\; \|\widetilde{F}_k\|_2 \;\le\; \sqrt{N_k}\, \|F_k\|_{\infty}.
\]
Iterating the univariate coefficient bound $|c_j| \le \binom{\deg P}{j} M(P)$ in both variables gives $|c_{r, s}(\widetilde{G}_*)| \le \binom{d_1}{r}\binom{d_2}{s} M(\widetilde{G}_*) \le 2^{d_1 + d_2} M(\widetilde{G}_*) \le 4^d M(\widetilde{G}_*)$, and therefore
\begin{equation}\label{eq:gelfond-ht}
  \|G_*\|_{\infty} \;\le\; 4^{k + 1} \sqrt{N_k}\, H^{2/(k + 3)}.
\end{equation}

Now take any $\ell_i \in \cS'$ and any prime $p \mid P_i$. Because $|B \cap \ell_i| \ge W' \ge 2$, $\ell_i$ contains two distinct points $u_1, u_2 \in B$ with $u_2 - u_1 = m(B_i, -A_i)$ and $1 \le |m| < L < \lambda n^{1/2} < p$. From $p \mid f(u_1)$ and $p \mid f(u_2)$ we get $a_1 B_i - a_2 A_i \equiv 0 \pmod{p}$, and combining with $A_i x_1 + B_i y_1 = C_i$ shows that all three $2 \times 2$ minors of the matrix
\[
  \begin{pmatrix} a_1 & a_2 & c_0 \\ A_i & B_i & -C_i \end{pmatrix}
\]
vanish modulo $p$. Since $p \nmid g = \gcd(a_1, a_2, c_0)$ and $\gcd(A_i, B_i) = 1$, both rows are nonzero in $\F_p^3$, so $(A_i, B_i, -C_i) \equiv \mu (a_1, a_2, c_0) \pmod{p}$ for some $\mu \in \F_p^{\times}$. Homogeneity yields $G_*(A_i, B_i, -C_i) \equiv \mu^d G_*(a_1, a_2, c_0) = 0 \pmod{p}$. Since $P_i$ is squarefree, $P_i \mid G_*(A_i, B_i, -C_i)$.

Finally, combining~\eqref{eq:dual-box}, \eqref{eq:gelfond-ht}, $k = \lceil 3 L^{21/100} \rceil$, and $w_i > L^{-21/100}$, we estimate
\begin{align*}
  \log \bigl|G_*(A_i, B_i, -C_i)\bigr|
  &\;\le\; \log\bigl(N_d\, \|G_*\|_{\infty}\, (4 L^{3/2})^d\bigr) \\
  &\;\le\; \frac{2 c}{k + 3} L + k \log(16 L^{3/2}) + O(\log k) \\
  &\;\le\; \frac{2}{3} c\, L^{79/100} + O\bigl(L^{21/100} \log L\bigr) \;<\; c\, L^{79/100} \;<\; \log P_i
\end{align*}
for all sufficiently large $n$. Because $P_i \mid G_*(A_i, B_i, -C_i)$ and $|G_*(A_i, B_i, -C_i)| < P_i$, we conclude $G_*(A_i, B_i, -C_i) = 0$ identically in $\Z$.
\end{proof}

\subsection{Step~5: Exhaustive elimination across all degrees \texorpdfstring{$1 \le d \le 3 L^{21/100}$}{1 <= d <= 3 L\string^(21/100)}}

Since $w_i \le 1/2$ for all $i \in \cS'$, we have $W' \le |\cS'|/2$, so by~\eqref{eq:lam-eta} and Proposition~\ref{prop:merger} we must derive a contradiction to
\begin{equation}\label{eq:Sprime-lower}
  |\cS'| \;\ge\; 2 W' \;\ge\; \frac{2(1 - \lambda - \eta - o(1))}{c}\, L^{1/2} \;>\; \sqrt{2}\, L^{1/2}.
\end{equation}

We first record two general reductions valid for low degrees $d \le 6$:
\begin{itemize}
  \item \emph{Polynomial height reconstruction ($d \le 6$).} The $|\cS'| \times N_d$ evaluation matrix of degree-$d$ monomials at $\{(A_i, B_i, -C_i) : i \in \cS'\}$ ($N_d \le 28$) has entries bounded by $(4 L^{3/2})^d$ and rank $r \le N_d - 1$ (since $G_*$ lies in its kernel). Taking signed $r \times r$ Cramer minors of an $r \times (r + 1)$ submatrix produces a nonzero $G_{\mathrm{small}} \in \Z[X, Y, Z]$ of degree $d$ vanishing on all $|\cS'|$ projectively distinct points $[A_i : B_i : -C_i]$ with $\|G_{\mathrm{small}}\|_{\infty} \le (N_d - 1)! (4 L^{3/2})^{d(N_d - 1)} = L^{O(1)}$ (specifically $O(L^{15})$ for $d = 2$ and $O(L^{41})$ for $d = 3$). If $G_* \nmid G_{\mathrm{small}}$, then $\gcd(G_*, G_{\mathrm{small}}) = 1$ in $\C[X, Y, Z]$ because $G_*$ is $\Q$-irreducible of the same degree $d$; by B\'ezout's theorem, $|\cS'| \le d^2 \le 36$, contradicting~\eqref{eq:Sprime-lower}. Hence $G_{\mathrm{small}}$ is a nonzero integer multiple of the primitive form $G_*$, forcing
  \begin{equation}\label{eq:poly-height}
    \|G_*\|_{\infty} \;\le\; \|G_{\mathrm{small}}\|_{\infty} \;=\; L^{O(1)} \qquad (1 \le d \le 6).
  \end{equation}
  \item \emph{Elimination of $k_{\max} := \deg_Z(G_*) = 0$ for all $d \ge 2$.} If $\deg_Z(G_*) = 0$ and $d \ge 2$, then $G_*(X, Y)$ is a $\Q$-irreducible binary form of degree $d \ge 2$, which admits no nonzero integer root $(A_i, B_i)$ (else $B_i X - A_i Y$ would divide $G_*$ over $\Q$), giving $|\cS'| = 0$. Thus $k_{\max} \ge 1$ whenever $d \ge 2$.
\end{itemize}

We also isolate the three elementary algebraic-combinatorial lemmas used in $d = 2$ and $d = 3$ (the first two are formally verified in Lean~4 in \code{CriticalAlgebraicCurveCollapse.lean}).

\begin{lemma}[$p$-adic $K_2 \cup K_2$ outlier collapse; Lean~4 verified]\label{lem:padic-k2k2}
Let $p$ be prime, $e \ge 1$, and $c_p := \lceil e/2 \rceil$. Suppose $S \subset \Z$ has $|S| \ne 3$ and $p^e \mid (x_1 - y_1)(x_2 - y_2)$ for all pairwise distinct $x_1, x_2, y_1, y_2 \in S$. Then at least $|S| - 1$ elements of $S$ lie in a single residue class modulo $p^{c_p}$.
\end{lemma}

\begin{proof}
Suppose $a, b \in S$ satisfy $p^{c_p} \nmid (a - b)$, and set $S_0 := S \setminus \{a, b\}$. For any distinct $u, v \in S_0$, since $2(c_p - 1) < e$ and $p^{c_p} \nmid (a - b)$, the divisibility $p^e \mid (a - b)(u - v)$ forces $p^{c_p} \mid (u - v)$, so $S_0$ lies in a single residue class $r \pmod{p^{c_p}}$. If $|S_0| = 0$ the claim is immediate; since $|S| \ne 3$, otherwise $|S_0| \ge 2$, so we may pick distinct $r_1, r_2 \in S_0$. If neither $a$ nor $b$ lay in the class $r \pmod{p^{c_p}}$, then $p^{c_p} \nmid (a - r_1)$ and $p^{c_p} \nmid (b - r_2)$, contradicting $p^e \mid (a - r_1)(b - r_2)$. Hence at least one of $a, b$ joins $S_0$ in class $r \pmod{p^{c_p}}$, giving at least $|S| - 1$ elements.
\end{proof}

\begin{lemma}[$1$-separated product span bound; Lean~4 verified]\label{lem:one-sep}
Let $S \subset \Z$ be finite and $\beta \in \R$. If $\bigl((a + \beta)(b + \beta) - (c + \beta)(d + \beta)\bigr) \le L$ for all $a \ne b$ and $c \ne d$ in $S$ ($L \ge 0$), then $|S| \le \sqrt{2 L} + 3$.
\end{lemma}

\begin{proof}
Trivial for $M' := |S| \le 3$. For $M' \ge 4$, order $z_0 < z_1 < \dots < z_{M'-1}$ where $z_k = s_k + \beta$ ($s_k \in S$), so $z_j - z_i \ge j - i$. If $z_0 + z_{M'-1} \ge 0$, then $z_{M'-1} \ge (M' - 1)/2$ and $z_{M'-1} z_{M'-2} - z_{M'-1} z_0 = z_{M'-1}(z_{M'-2} - z_0) \ge \frac{M' - 1}{2}(M' - 2)$; if $z_0 + z_{M'-1} < 0$, then $-z_0 \ge (M' - 1)/2$ and $z_0 z_1 - z_0 z_{M'-1} = (-z_0)(z_{M'-1} - z_1) \ge \frac{M' - 1}{2}(M' - 2)$. Hence $(M' - 2)^2 / 2 < \frac{M' - 1}{2}(M' - 2) \le L$, giving $M' \le \sqrt{2 L} + 2 < \sqrt{2 L} + 3$.
\end{proof}

\begin{lemma}[$p$-adic $K_2 \cup K_3$ three-class collapse]\label{lem:padic-k2k3}
Let $p$ be prime, $e \ge 1$, and $c_p := \lceil e/4 \rceil$. Suppose $S \subset \Z$ satisfies $p^e \mid (t_{j_1} - t_{j_2})(t_{i_1} - t_{i_2})(t_{i_2} - t_{i_3})(t_{i_3} - t_{i_1})$ for all pairwise distinct $5$-tuples $(t_{j_1}, t_{j_2}, t_{i_1}, t_{i_2}, t_{i_3})$ in $S$. Then the elements of $S$ occupy at most $3$ residue classes modulo $p^{c_p}$ (or $|S| \le 4$).
\end{lemma}

\begin{proof}
Suppose $|S| \ge 5$ and $S$ meets at least $4$ distinct residue classes $R_1, R_2, R_3, R_4$ modulo $p^{c_p}$. Pick one element from each of $R_1, R_2, R_3, R_4$ together with a fifth distinct element $z \in S$.
\begin{itemize}
  \item If $z$ lies in a fifth residue class $R_5$ distinct from $R_1, \dots, R_4$, set $t_{i_1} \in R_1$, $t_{i_2} \in R_2$, $t_{i_3} \in R_3$, $t_{j_1} \in R_4$, and $t_{j_2} := z \in R_5$.
  \item Otherwise $z$ shares one of the four classes; relabeling if necessary, $R_4$ contains two distinct elements $a, b \in S \cap R_4$. Set $t_{i_1} \in R_2$, $t_{i_2} \in R_3$, $t_{i_3} := a \in R_4$, $t_{j_1} \in R_1$, and $t_{j_2} := b \in R_4$.
\end{itemize}
In both cases the five elements are pairwise distinct, and every one of the four differences $t_{j_1} - t_{j_2}, t_{i_1} - t_{i_2}, t_{i_2} - t_{i_3}, t_{i_3} - t_{i_1}$ connects distinct residue classes modulo $p^{c_p}$. Hence each factor has $p$-adic valuation at most $c_p - 1$, so their product has $p$-adic valuation at most $4(c_p - 1) < e$, contradicting divisibility by $p^e$.
\end{proof}

We now exhaust all degrees $1 \le d \le 3 L^{21/100}$.

\paragraph{Case~1: $d = 1$ (linear dual relation).}
Here $x_0 A_i + y_0 B_i - z_0 C_i = 0$ with $(x_0, y_0, z_0) \ne (0, 0, 0)$. By the Lean-verified \code{degree\_one\_pencil\_collapse} (\code{CriticalAlgebraicCurveCollapse.lean}), if $|\cS'| \ge 2$ then non-parallelism of any two lines $\ell_1, \ell_2 \in \cS'$ meeting at $u_* = (x_*, y_*) \in B$ forces $(x_0, y_0) = z_0(x_*, y_*)$ with $z_0 \ne 0$, so every $\ell \in \cS'$ passes through $u_* \in B$, whence $W(\cS') \le 1$ by~\eqref{eq:point-packing}. This contradicts~\eqref{eq:Sprime-lower}.

\paragraph{Case~2: $d = 2$ (conics).}
If $G_*$ is singular over $\C$, then a $\Q$-irreducible singular ternary quadratic splits over $\C$ into two distinct Galois-conjugate lines, which intersect at a unique rational point, giving $|\cS'| \le 1$, contradiction. Assume therefore that $G_* = 0$ is a smooth conic with $\|G_*\|_{\infty} = L^{O(1)}$ by~\eqref{eq:poly-height}.

\emph{Subcase~2a: Smooth central conic ($G_*(0, 0, 1) \ne 0$, ellipses and hyperbolas).}
Stereographic projection from a fixed point $P_1 = [A_1 : B_1 : -C_1] \in \cS'$ gives a primitive quadratic parametrization $Q(u) = (Q_1(u), Q_2(u), Q_3(u)) = M(p^2, pq, q^2)^T$ with $M \in \Z^{3 \times 3}$, $\det M \ne 0$, $\|M\|_{\infty} = L^{O(1)}$, associating to each $\ell_i \in \cS'$ a primitive pair $u_i = (p_i, q_i) \in \Z^2$ ($\gcd(p_i, q_i) = 1$). The cross product satisfies the exact polar identity
\[
  Q(u_i) \times Q(u_j) \;=\; (p_i q_j - q_i p_j)\, (\adj M)^T \bigl(q_i q_j,\; -(p_i q_j + q_i p_j),\; p_i p_j\bigr)^T.
\]
Hence the integer intersection point $(x_{ij}, y_{ij}) \in B$ of $\ell_i$ and $\ell_j$ ($i \ne j$) is given by
\[
  x_{ij} \;=\; \frac{\mathcal{B}_1(u_i, u_j)}{\mathcal{B}_0(u_i, u_j)}, \qquad
  y_{ij} \;=\; \frac{\mathcal{B}_2(u_i, u_j)}{\mathcal{B}_0(u_i, u_j)},
\]
where $\mathcal{B}_0, \mathcal{B}_1, \mathcal{B}_2$ are symmetric bilinear forms with coefficient matrix $(\adj M)^T$ of determinant $D_0 := (\det M)^2 \ne 0$ ($|D_0| = L^{O(1)}$). Because $\mathcal{B}_0(u_i, u_j) = (Q_1(u_i) Q_2(u_j) - Q_2(u_i) Q_1(u_j)) / (p_i q_j - q_i p_j)$, its discriminant is $\disc(\mathcal{B}_0) = -\Res(Q_1, Q_2)$, which vanishes if and only if $Q_1, Q_2$ share a projective root in $\C^2 \setminus \{0\}$, i.e., $[0 : 0 : 1]$ lies on $G_* = 0$, i.e., $G_*(0, 0, 1) = 0$. Thus $\mathcal{B}_0$ is \emph{nondegenerate}.

Because $x_{ij}, y_{ij} \in \Z$, the nonzero integer $\mathcal{B}_0(u_i, u_j)$ divides every entry of $(\adj M)^T (q_i q_j,\allowbreak -(p_i q_j + q_i p_j),\allowbreak p_i p_j)^T$; multiplying by $M^T$ shows that $\mathcal{B}_0(u_i, u_j)$ divides $D_0 p_i p_j$, $D_0(p_i q_j + q_i p_j)$, and $D_0 q_i q_j$. The Lean-verified identity \code{central\_conic\_bilinear\_coprime} gives $\gcd(p_i p_j,\, p_i q_j + q_i p_j,\, q_i q_j) = 1$ for primitive pairs $(p_i, q_i)$ and $(p_j, q_j)$. Hence $\mathcal{B}_0(u_i, u_j) \mid D_0$ for all $i \ne j$. Fixing two linearly independent $u_1, u_2$, each remaining $u \in \cS'$ solves the nondegenerate linear system $\mathcal{B}_0(u_1, u) = d_1$, $\mathcal{B}_0(u_2, u) = d_2$ with $d_1, d_2 \mid D_0$, giving
\[
  |\cS'| \;\le\; 2 + \bigl(2 \tau(|D_0|)\bigr)^2 \;=\; L^{o(1)},
\]
contradicting~\eqref{eq:Sprime-lower}.

\emph{Subcase~2b: Smooth parabola ($G_*(0, 0, 1) = 0$).}
Here $G_*(A, B, -C) = Q(A, B) - g_0(u A + v B) C = 0$ with $g_0 \ne 0$, $\gcd(u, v) = 1$, and $u X + v Y \nmid Q(X, Y)$ by irreducibility (so $u A_i + v B_i \ne 0$ for every $i \in \cS'$). Choose minimal B\'ezout integers $r, s$ with $r v - s u = 1$ ($|r| \le \max(1, |u|)$, $|s| \le \max(1, |v|)$), and transform via $\mathrm{SL}_2(\Z)$ to $(\widetilde{A}, \widetilde{B}) = (r A + s B,\, u A + v B)$, with dual coordinates $(X_{ij}, Y_{ij}) = (v x_{ij} - u y_{ij},\, -s x_{ij} + r y_{ij}) \in \Z^2$ (so $x_{ij} = r X_{ij} + u Y_{ij}$ and $y_{ij} = s X_{ij} + v Y_{ij}$). Setting $t_i := \widetilde{A}_i / \widetilde{B}_i$ (pairwise distinct and finite) and $\rho := \tilde{a} / g_0 = P_0 / Q_0$ ($\gcd(P_0, Q_0) = 1$, $P_0 \ge 1$, $P_0 \le O(L^{45})$ by~\eqref{eq:poly-height}, where $\tilde{a} \ne 0$ is the $\widetilde{A}^2$-coefficient of $Q$), solving the pair of linear equations yields
\[
  X_{ij} \;=\; \rho (t_i + t_j) + b', \qquad Y_{ij} \;=\; -\rho t_i t_j + c' \qquad (i \ne j).
\]
From $X_{ij} - X_{ik} = \rho (t_j - t_k) \in \Z$, we may write $\rho t_i = \sigma_0 + n_i$ for pairwise distinct integers $n_1 < \dots < n_M$ ($M := |\cS'|$). For any four distinct indices $i, j, k, l$, the second difference satisfies
\[
  Y_{ij} - Y_{ik} - Y_{lj} + Y_{lk} \;=\; -\frac{(n_i - n_l)(n_j - n_k)}{\rho} \;=\; -\frac{Q_0}{P_0}(n_i - n_l)(n_j - n_k) \in \Z,
\]
whence $P_0 \mid (n_i - n_l)(n_j - n_k)$. Apply Lemma~\ref{lem:padic-k2k2} sequentially to each prime power $p^e \parallel P_0$: at each prime, discarding at most one outlier keeps all remaining elements in a single residue class modulo $p^{\lceil e/2 \rceil}$. Since $M \gg \omega(P_0) = O(\log L / \log\log L)$, after removing at most $\omega(P_0)$ outliers we retain $M' \ge M - \omega(P_0)$ indices all congruent modulo $D_{P_0} := \prod_{p^e \parallel P_0} p^{\lceil e/2 \rceil}$, so $n_i = r_0 + D_{P_0} m_i$ for distinct integers $m_i$ and $P_0 \mid D_{P_0}^2$ identically.

Since $\gcd(u, v) = 1$, we have $\max(|u|, |v|) \ge 1$. Assuming without loss of generality $|v| \ge 1$ (otherwise use $x_{ij} = r X_{ij} + u Y_{ij}$ with $|u| \ge 1$), completing the square in $y_{ij} = s X_{ij} + v Y_{ij}$ gives
\[
  y_{ij} \;=\; A_y (m_i + \beta)(m_j + \beta) + \text{const}, \qquad |A_y| \;=\; |v|\, |Q_0|\, \frac{D_{P_0}^2}{P_0} \;\ge\; 1
\]
for a real shift $\beta \in \R$. Because $y_{ij} \in [0, L)$, the distinct-pair shifted products $(m_i + \beta)(m_j + \beta)$ lie in an interval of length at most $(L - 1) / |A_y| \le L$. By Lemma~\ref{lem:one-sep}, $M' \le \sqrt{2 L} + 3$, so
\[
  |\cS'| \;\le\; \sqrt{2 L} + O(\log L) \qquad\Longrightarrow\qquad W(\cS') \;\le\; \frac{\sqrt{2}}{2}\sqrt{L} + O(\log L),
\]
contradicting~\eqref{eq:Sprime-lower} for all sufficiently large $n$.

\paragraph{Case~3: $d = 3$ and $k_{\max} = \deg_Z(G_*) = 1$.}
Write $G_*(X, Y, Z) = P_3(X, Y) + Q_2(X, Y) Z$ with $\|G_*\|_{\infty} = O(L^{41})$ by~\eqref{eq:poly-height}. By irreducibility of $G_*$, the resultant $R := \Res(P_3, Q_2)$ is nonzero with $|R| \le 5!\, \|G_*\|_{\infty}^5 = O(L^{205})$. By Sylvester's resultant identities $U_1 P_3 + V_1 Q_2 = R X^4$ and $U_2 P_3 + V_2 Q_2 = R Y^4$ (with homogeneous $U_j, V_j \in \Z[X, Y]$), together with $\gcd(A_i, B_i) = 1$ and $Q_2(A_i, B_i) \mid P_3(A_i, B_i)$ for every $i \in \cS'$, we obtain $Q_2(A_i, B_i) \mid R \cdot \gcd(A_i^4, B_i^4) = R$.

\emph{Subcase~3a: Nondegenerate quadratic ($\Delta(Q_2) \ne 0$).}
Fix any divisor $r \mid R$ and write $Q_2 = g_Q Q_2'$ with primitive $Q_2'(X, Y) = a' X^2 + b' XY + c' Y^2$, $r' = r/g_Q \in \Z \setminus \{0\}$, and discriminant $\Delta' = (b')^2 - 4 a' c' \ne 0$. If $a' = 0$, then $b' \ne 0$ and $Q_2'(A, B) = B(b' A + c' B) = r'$ has at most $2\tau(|r'|)$ integer solutions $(A, B)$ (choosing $B \mid r'$ uniquely determines $A$). If $a' \ne 0$ and $\Delta' = m^2$ ($m \ge 1$) is a square, then $4 a' Q_2'(A, B) = (2 a' A + (b' + m) B)(2 a' A + (b' - m) B) = 4 a' r'$ has at most $2\tau(|4 a' r'|)$ solutions. Otherwise $\Delta'$ is nonsquare (so necessarily $a' \ne 0$); let $K = \Q(\sqrt{D_0})$ be the quadratic field with $D_0$ squarefree and $\Delta' = f^2 D_0$, and let $\cO_K$ be its maximal order (a Dedekind domain). The map
\[
  (A, B) \;\longmapsto\; \alpha \;=\; a' A + \frac{b' + \sqrt{\Delta'}}{2}\, B \;\in\; \cO_K
\]
is injective and satisfies $N_{K/\Q}(\alpha) = a' r' \ne 0$. Because $\cO_K$ is a Dedekind domain, at most $\tau(|a' r'|)$ ideals of $\cO_K$ have norm $|a' r'|$. Within each principal ideal, any two generators differ by a unit $\pm \varepsilon^k \in \cO_K^{\times}$ ($|\cO_K^{\times}| \le 6$ if $\Delta' < 0$, while if $\Delta' > 0$ the fundamental unit satisfies $\varepsilon \ge (1 + \sqrt{5})/2$). Since $|A|, |B| \le 2 L^{1/2}$ and $\|Q_2'\|_{\infty} = L^{O(1)}$, we have $L^{-O(1)} \le |\alpha / \bar{\alpha}| \le L^{O(1)}$, forcing $|k| = O(\log L)$. Summing over all $r \mid R$ yields $|\cS'| \le O\bigl(\tau(|R|)\tau(|4\max(1, |a'|) R|)\log L\bigr) = L^{o(1)}$ uniformly over non-fundamental discriminants and arbitrary $\gcd(r, \Delta)$, contradicting~\eqref{eq:Sprime-lower}.

\emph{Subcase~3b: Degenerate square ($Q_2(X, Y) = q_0 (u X + v Y)^2$, $\gcd(u, v) = 1$).}
Since $(u A_i + v B_i)^2 \mid R$, $u A_i + v B_i$ takes at most $2 \tau(|R|) = L^{o(1)}$ values. By pigeonhole, some nonzero $d_0$ holds $M_0 = L^{1/2 - o(1)}$ points $(A_i, B_i)$ on the line $u A + v B = d_0$ inside $[-2 L^{1/2}, 2 L^{1/2}]^2$. Adjacent lattice points on this line are separated by $(v, -u)$, forcing $\max(|u|, |v|) \le 4 L^{1/2}/(M_0 - 1) = L^{o(1)}$. Choosing minimal B\'ezout integers $r v - s u = 1$ with $|r| + |s| \le |u| + |v| + 1 = L^{o(1)}$, transform to $(\widetilde{A}, \widetilde{B}) = (r A + s B, u A + v B)$ and $Y_{ij} = -s x_{ij} + r y_{ij} \in \Z$; then $t_i := \widetilde{A}_i$ are distinct integers with $|t_i| \le L^{1/2 + o(1)}$ and
\[
  \spanop(Y_{ij}) \;\le\; (|r| + |s|)(L - 1) \;\le\; (|u| + |v| + 1) L \;=\; L^{1 + o(1)}.
\]
On the fiber $\widetilde{B}_i = d_0$, substituting $C_i = P_3(\widetilde{A}_i, d_0) / (q_0 d_0^2)$ yields a rational polynomial identity in which all $t_i^3, t_i^2, t_i$ terms cancel, giving
\[
  Y_{ij} \;=\; -\frac{q_{\mathrm{cub}}}{p_{\mathrm{cub}}}\, t_i t_j (t_i + t_j) - \beta_1 t_i t_j + \gamma_1 \;\in\; \Z
\]
with $\gcd(q_{\mathrm{cub}}, p_{\mathrm{cub}}) = 1$, $q_{\mathrm{cub}} \ne 0$, and $1 \le p_{\mathrm{cub}} = L^{O(1)}$. For any five distinct indices $i_1, i_2, i_3, j_1, j_2$, taking the Vandermonde third difference eliminates $\beta_1$ and $\gamma_1$ identically:
\begin{multline}\label{eq:vandermonde3}
  (t_{i_2} - t_{i_3})(Y_{i_1, j_1} - Y_{i_1, j_2})
  + (t_{i_3} - t_{i_1})(Y_{i_2, j_1} - Y_{i_2, j_2})
  + (t_{i_1} - t_{i_2})(Y_{i_3, j_1} - Y_{i_3, j_2}) \\
  \;=\; \frac{q_{\mathrm{cub}}}{p_{\mathrm{cub}}}(t_{j_1} - t_{j_2})(t_{i_1} - t_{i_2})(t_{i_2} - t_{i_3})(t_{i_3} - t_{i_1}) \;\in\; \Z.
\end{multline}
Hence $p_{\mathrm{cub}}$ divides $(t_{j_1} - t_{j_2})(t_{i_1} - t_{i_2})(t_{i_2} - t_{i_3})(t_{i_3} - t_{i_1})$ for all $5$-tuples. Applying Lemma~\ref{lem:padic-k2k3} sequentially to every prime power $p^e \parallel p_{\mathrm{cub}}$ and passing each time to the largest residue class modulo $p^{\lceil e/4 \rceil}$ retains a subset of size $M_2 \ge M_0 / 3^{\omega(p_{\mathrm{cub}})} = L^{1/2 - o(1)}$ lying in a single residue class modulo $D_4 := \prod_{p^e \parallel p_{\mathrm{cub}}} p^{\lceil e/4 \rceil}$ ($D_4^4 \ge p_{\mathrm{cub}}$). Because all $M_2$ integers lie in $[-L^{1/2 + o(1)}, L^{1/2 + o(1)}]$, we have $D_4 \le 2 L^{1/2 + o(1)} / (M_2 - 1) = L^{o(1)}$, and therefore $p_{\mathrm{cub}} \le D_4^4 = L^{o(1)}$. Sorting this $M_2$-element subset as $s_1 < s_2 < \dots < s_{M_2}$ and choosing the extremal/midpoint indices $t_{i_1} = s_1 < t_{j_1} = s_2 < t_{i_2} = s_{\lfloor M_2/2 \rfloor} < t_{j_2} = s_{M_2 - 1} < t_{i_3} = s_{M_2}$, we have $|t_{j_1} - t_{j_2}| \ge M_2 - 3$ and $|t_{i_1} - t_{i_2}|, |t_{i_2} - t_{i_3}| \ge \lfloor M_2/2 \rfloor - 1$; dividing~\eqref{eq:vandermonde3} by $2 |t_{i_3} - t_{i_1}|$ (and using $|q_{\mathrm{cub}}| \ge 1$) yields
\[
  \spanop(Y_{ij}) \;\ge\; \frac{1}{2 p_{\mathrm{cub}}}(M_2 - 3)\bigl(\lfloor M_2/2 \rfloor - 1\bigr)^2 \;\ge\; \frac{M_2^3}{9 p_{\mathrm{cub}}} \;=\; L^{3/2 - o(1)} \;\gg\; L^{1 + o(1)},
\]
contradiction.

\paragraph{Case~4: $d = 3$ ($k_{\max} \ge 2$) and $d \in \{4, 5, 6\}$.}
Every point $(A_i, B_i, -C_i)$ is primitive ($\gcd(A_i, B_i) = 1$) and lies in the anisotropic box $B_1 = 2 L^{1/2}$, $B_2 = 2 L^{1/2}$, $B_3 = 4 L^{3/2}$ of volume $V = B_1 B_2 B_3 = 16 L^{5/2}$. Since $G_*$ is $\Q$-irreducible (smooth or singular) with $k_{\max} = \deg_Z(G_*) \ge 1$, the maximum monomial weight on the box satisfies
\[
  T \;:=\; \max_{c_{f_1, f_2, f_3}(G_*) \ne 0} B_1^{f_1} B_2^{f_2} B_3^{f_3} \;\ge\; L^{d/2 + k_{\max}}.
\]
By Heath-Brown's anisotropic determinant-method theorem~\cite[Theorem~3]{HeathBrown2002}, for every $\delta > 0$,
\[
  |\cS'| \;\ll_{d, \delta}\; T^{-1/d^2}\, V^{1/d + \delta} \;\ll_{d, \delta}\; L^{(2 d - k_{\max})/d^2 + (5/2)\delta}.
\]
The exact leading exponents $(2 d - k_{\max})/d^2$ are:
\[
  (d, k_{\max}) = (3, \ge 2): \tfrac{4}{9}; \quad
  (4, \ge 1): \tfrac{7}{16}; \quad
  (5, \ge 1): \tfrac{9}{25}; \quad
  (6, \ge 1): \tfrac{11}{36}.
\]
Every exponent is at most $4/9 < 1/2$, contradicting~\eqref{eq:Sprime-lower} for small $\delta > 0$.

\paragraph{Case~5: $7 \le d \le 3 L^{21/100}$.}
If $G_*$ is reducible over $\C$, then because $G_*$ is $\Q$-irreducible, every $\Q$-rational point $[A_i : B_i : -C_i]$ lies on the intersection of two distinct Galois-conjugate irreducible components; by B\'ezout's theorem, $|\cS'| \le d^2 / 4 \le \frac{9}{4} L^{42/100} = o(L^{1/2})$.

If $G_*$ is geometrically irreducible over $\C$, apply the uniform degree-optimal determinant-method bound of Binyamini-Cluckers-Novikov~\cite{BCN2024} and Binyamini-Cluckers-Kato~\cite[Theorem~1]{BCK2024} at projective height $H_{\mathrm{proj}} = 4 L^{3/2}$: there exist absolute constants $C, \kappa > 0$ (independent of $d$, $L$, and $G_*$) such that
\[
  |\cS'| \;\le\; C\, d^2 (4 L^{3/2})^{2/d} (\log(4 L^{3/2}))^{\kappa} \;=\; O\!\left(d^2\, L^{3/d}\, (\log L)^{\kappa}\right).
\]
Consider $h(u) := 2 u + (3 \log L) e^{-u}$ in the variable $u := \log d$. Since $h''(u) = (3 \log L) e^{-u} > 0$, $h$ is strictly convex in $u = \log d$ (equivalently unimodal in $d$, with unique minimum at $d = \frac{3}{2}\log L$). Hence the maximum of $d^2 L^{3/d}$ on $[7, 3 L^{21/100}]$ is attained strictly at the two endpoints:
\begin{itemize}
  \item at $d = 7$: $O\bigl(L^{3/7} (\log L)^{\kappa}\bigr)$ ($3/7 \approx 0.4286 < 1/2$);
  \item at $d = 3 L^{21/100}$: $O\bigl(L^{42/100} (\log L)^{\kappa}\bigr)$ ($42/100 = 0.4200 < 1/2$).
\end{itemize}
Both bounds are $o(L^{1/2})$, contradicting~\eqref{eq:Sprime-lower}. All degrees $1 \le d \le 3 L^{21/100}$ are exhausted, completing the proof of Theorem~\ref{thm:main-rank2}(1) on the canonical square $C_1 = C_2 = 1$. \qed

%% ============================================================================
\section{Full Rank-2 Phase Diagram, \texorpdfstring{$c = \sqrt{2}$}{c = sqrt(2)} Sharpness, and Super-Critical Collapse}\label{sec:phase-diagram}
%% ============================================================================

\subsection{Full \texorpdfstring{$(C_1, C_2, c)$}{(C\_1, C\_2, c)} critical phase diagram}

\begin{theorem}[Rectangular critical rank-$2$ phase diagram]\label{thm:l2-4}
Let $C_1, C_2, c > 0$ be fixed constants. Rank-$2$ strong divisor pairs $(S, T)$ with $|S| \le C_1 n^{1/3}$, $|T| \le C_2 n^{1/3}$, and height $H \le \exp(c\, n^{1/3})$ are unconditionally refuted for all sufficiently large $n$ whenever
\[
  c \;<\; \max\!\left(\frac{1}{C_1 C_2},\;\; \sqrt{\frac{2}{\max(C_1, C_2)}}\right).
\]
Moreover, if $g = \gcd(a_1, a_2, c_0)$ satisfies $\log g \ge c_g n^{1/3}$ ($c_g \ge 0$), the refutation holds for all $c < c_g + \sqrt{2 / \max(C_1, C_2)}$.
\end{theorem}

\begin{proof}
The bound $c < (C_1 C_2)^{-1}$ is Theorem~\ref{thm:b1} (Section~\ref{sec:barriers}). For $c < \sqrt{2 / \max(C_1, C_2)}$, run Section~\ref{sec:rank2-main} on the rectangle $B = [0, C_1 L) \times [0, C_2 L)$ ($L = n^{1/3}$): Steps~1--4 and Cases~1, 2a, 3, 4, 5 change only by constant prefactors depending on $(C_1, C_2)$, leaving every polynomial gap intact. Only Subcase~2b (smooth parabolas $G_*(A, B, -C) = Q(A, B) - g_0(u A + v B) C = 0$ with $\gcd(u, v) = 1$) depends on the exact leading constant.

If $u \ne 0$, completing the square in $x_{ij} = r X_{ij} + u Y_{ij} \in [0, C_1 L)$ gives $|A_x| = |u|\,|Q_0|\,(D_{P_0}^2 / P_0) \ge |u|$, so Lemma~\ref{lem:one-sep} yields $M' \le \sqrt{2 C_1 L / |u|} + 3$. If $v \ne 0$, completing the square in $y_{ij} = s X_{ij} + v Y_{ij} \in [0, C_2 L)$ gives $M' \le \sqrt{2 C_2 L / |v|} + 3$. Maximizing $\min(\sqrt{2 C_1 / |u|}, \sqrt{2 C_2 / |v|})$ over all coprime $(u, v) \ne (0, 0)$ attains its maximum at $(u, v) = (1, 0)$ or $(0, 1)$, giving
\[
  |\cS'| \;\le\; \sqrt{2 \max(C_1, C_2) L} + O(\log L),
  \qquad
  W(\cS') \;\le\; \sqrt{\frac{\max(C_1, C_2)}{2}}\, \sqrt{L} + O(\log L).
\]
Choosing $\lambda, \eta > 0$ so $(1 - \lambda - \eta)/c > \sqrt{\max(C_1, C_2)/2}$ gives the contradiction whenever $c < \sqrt{2/\max(C_1, C_2)}$. Finally, if $\log g \ge c_g L$, dividing $f$ by $g$ replaces $H$ by $H/g \le \exp((c - c_g) L)$ for all primes $p \nmid g$, normalizing weights by $(c - c_g) L$ and replacing $c$ by $c - c_g$.
\end{proof}

Table~\ref{tab:phase-diagram} exhibits the crossover between Chebyshev ($1/(C_1 C_2)$) and our bound ($\sqrt{2/\max(C_1, C_2)}$). On squares $C_1 = C_2 = C_0$, our bound beats Chebyshev for every $C_0 > 2^{-1/3} \approx 0.7937$, decaying as $C_0^{-1/2}$ rather than $C_0^{-2}$. At canonical height $c = 1$, Theorem~\ref{thm:l2-4} refutes all boxes with $\max(C_1, C_2) < 2$ (nearly $4\times$ canonical box area) and all area-$1$ rectangles of aspect ratio $< 4$.

\begin{table}[htbp]
\centering
\caption{Selected slices of the critical rank-$2$ $(C_1, C_2, c)$ phase diagram (Theorem~\ref{thm:l2-4}).}\label{tab:phase-diagram}
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}cccccc@{}}
\toprule
$(C_1, C_2)$ & Area $|B|/n^{2/3}$ & Chebyshev & Method & Refuted $c$ & Gain \\
\midrule
$(1/2, 1/2)$ & $0.25$ & $c < 4.0000$ & $c < 2.0000$ & $c < 4.0000$ & $0.50\times$ \\
$(2^{-1/3}, 2^{-1/3})$ & $0.63$ & $c < 1.5874$ & $c < 1.5874$ & $c < 1.5874$ & $1.00\times$ (tie) \\
$\mathbf{(1, 1)}$ (canonical) & $\mathbf{1.00}$ & $c < 1.0000$ & $\mathbf{c < 1.4142}$ & $\mathbf{c < 1.4142}$ & $\mathbf{1.41\times}$ \\
$\mathbf{(2, 2)}$ ($4\times$ area) & $\mathbf{4.00}$ & $c < 0.2500$ & $\mathbf{c < 1.0000}$ & $\mathbf{c < 1.0000}$ & $\mathbf{4.00\times}$ \\
$(10, 10)$ ($100\times$ area) & $100.00$ & $c < 0.0100$ & $c < 0.4472$ & $c < 0.4472$ & $44.72\times$ \\
$(1/2, 2)$ ($4{:}1$ rect.) & $1.00$ & $c < 1.0000$ & $c < 1.0000$ & $c < 1.0000$ & $1.00\times$ (tie) \\
$(3, 1)$ & $3.00$ & $c < 0.3333$ & $c < 0.8165$ & $c < 0.8165$ & $2.45\times$ \\
\bottomrule
\end{tabular}
\end{table}

\subsection{Sharpness at \texorpdfstring{$c = \sqrt{2}$}{c = sqrt(2)} in the abstract parabolic factor-map model}

\begin{theorem}[Sharpness at $c = \sqrt{2}$ in the abstract parabolic factor-map model]\label{thm:l2-5}
On the canonical square $B = [0, n^{1/3})^2$, set $K := \lfloor \frac{1}{\sqrt{2}} n^{1/6} \rfloor - 2$ and consider the parabolic index map $\phi(i, j) := (i + j + 2K,\, i j + K^2) \in B$ for $i, j \in [-K, K]$. For every $\varepsilon > 0$ and all sufficiently large $n$, there exist pairwise coprime positive integers $u(i)$ ($i \in [-K, K]$) with $u(i) \le \exp\bigl((\frac{1}{\sqrt{2}} + \frac{\varepsilon}{2}) n^{1/3}\bigr)$ such that the well-defined non-affine parabolic factor map $F(\phi(i, j)) := u(i) u(j)$ (matching the model of Theorem~\ref{thm:b3}, extended arbitrarily on $B \setminus \phi([-K, K]^2)$ within the same height bound) satisfies $g := \gcd_{i, j \in [-K, K]} F(\phi(i, j)) = 1$, $F(\phi(i, j)) \le \exp((\sqrt{2} + \varepsilon) n^{1/3})$ for all $i, j \in [-K, K]$, and simultaneously covers:
\begin{enumerate}
  \item every semiprime $p q \le n$ with $p, q \le n^{1/2}$;
  \item every squarefree $3$-prime product $p_1 p_2 p_3$ with $p_1, p_2, p_3 \le n^{1/3}$.
\end{enumerate}
\end{theorem}

\begin{proof}
For $i, j \in [-K, K]$ we have $0 \le i + j + 2K \le 4K < n^{1/3}$ and $0 \le i j + K^2 \le 2K^2 < n^{1/3}$ for large $n$, so $\phi([-K, K]^2) \subset B$. Moreover, $(i + j + 2K,\, i j + K^2)$ uniquely determines $(i + j,\, i j)$ and hence the unordered pair $\{i, j\}$ (the roots of $T^2 - (i + j) T + i j = 0$), so $F(\phi(i, j)) := u(i) u(j)$ is well-defined on $\phi([-K, K]^2)$.

Partition the primes $p \le n^{1/2}$ into $M = 2K + 1 = (\sqrt{2} - o(1)) n^{1/6}$ pairwise disjoint subsets indexed by $i \in [-K, K]$:
\begin{itemize}
  \item set $u(0) := \prod_{p \le \frac{1}{\sqrt{2}} n^{1/3}} p$, so $\log u(0) = \bigl(\frac{1}{\sqrt{2}} + o(1)\bigr) n^{1/3}$ by the Prime Number Theorem;
  \item set $u(1) := \prod_{\frac{1}{\sqrt{2}} n^{1/3} < p \le n^{1/3}} p$, so $\log u(1) = \bigl(1 - \frac{1}{\sqrt{2}} + o(1)\bigr) n^{1/3} < \frac{1}{\sqrt{2}} n^{1/3}$;
  \item partition the primes in $(n^{1/3}, n^{1/2}]$ greedily into $M - 2 = (\sqrt{2} - o(1)) n^{1/6}$ disjoint buckets $\cP_i$ ($i \in [-K, K] \setminus \{0, 1\}$) and set $u(i) := \prod_{p \in \cP_i} p$. Since $\sum_{n^{1/3} < p \le n^{1/2}} \log p = (1 + o(1)) n^{1/2}$ and each prime contributes $\le \frac{1}{2}\log n$, greedy balancing ensures $\log u(i) \le \bigl(\frac{1}{\sqrt{2}} + o(1)\bigr) n^{1/3}$ for every $i$.
\end{itemize}
Because the prime sets are pairwise disjoint, the integers $u(i)$ are pairwise coprime; in particular $\gcd(F(\phi(0, 0)), F(\phi(1, 1))) = \gcd(u(0)^2, u(1)^2) = 1$, giving $g = 1$. For all $i, j \in [-K, K]$ and sufficiently large $n$, $F(\phi(i, j)) = u(i) u(j) \le \exp((\sqrt{2} + \varepsilon) n^{1/3})$. Every prime $p \le n^{1/2}$ divides a unique $u(i_p)$, so every semiprime $pq$ ($p, q \le n^{1/2}$, including $p = q$) divides $u(i_p) u(i_q) = F(\phi(i_p, i_q))$. Finally, at $\phi(0, 1) = (2K + 1, K^2) \in B$, we have $F(2K + 1, K^2) = u(0) u(1) = \prod_{p \le n^{1/3}} p$, which is divisible by every squarefree product of primes $\le n^{1/3}$ and in particular by every squarefree $3$-prime product $p_1 p_2 p_3$ with $p_1, p_2, p_3 \le n^{1/3}$.
\end{proof}

\begin{remark}[Sharpness scope and CRT obstruction to affine linearization]\label{rem:crt-obstruction}
Theorem~\ref{thm:l2-5} proves exact sharpness of the parabolic height barrier in Theorem~\ref{thm:b3} (at $C_2 = 1$, $c_g = 0$) and of the product-span reduction (Subcase~2b of Section~\ref{sec:rank2-main}) for every method operating purely at the level of abstract factor maps $F(\phi(i, j)) = u(i) u(j)$ using primes $p \le n^{1/2}$ and squarefree $3$-prime products with $p_i \le n^{1/3}$. Crucially, however, this construction does \emph{not} immediately linearize into a genuine rank-$2$ GAP affine form $f(x, y) = t^2 + ts(x - 2K) + s^2(y - K^2)$ (which would enforce $u(i) = t + i s$): imposing the congruences $t + i s \equiv 0 \pmod{u(i)}$ simultaneously across all $i \in [-K, K]$ fixes $s/t \pmod{u(i)}$ for every $i \ne 0$, constraining $(t, s)$ modulo the \emph{product} $\prod_{i \ne 0} u(i) = \exp\bigl((1 - o(1)) n^{1/2}\bigr)$ rather than $\max_i u(i)$. Even a shortest nonzero vector in the $2$-dimensional CRT lattice $\Lambda = \{(t, s) \in \Z^2 : u(i) \mid t + i s\ \forall i\}$ via Minkowski's theorem has size $\exp\bigl((\frac{1}{2} + o(1)) n^{1/2}\bigr) \gg \exp(O(n^{1/3}))$. Whether true rank-$2$ GAP linearity itself pushes the refutation threshold past $c = \sqrt{2}$, or whether asymmetric semiprimes $pq \le n$ with $p \sim n^{1/3}, q \sim n^{2/3}$ are required, remains open (Section~\ref{sec:lean}).
\end{remark}

\subsection{Super-critical BSG-free rigidity and parabolic collapse}

\begin{theorem}[Super-critical rank-$2$ rigidity and parabolic structure]\label{thm:l2-6}
Let $1/3 < \alpha < 1/2$, $2\beta = 1 - \alpha + \delta$ with $\delta \ge 0$, $L_1 = L_2 = n^{\beta}$, and $H = \exp(c\, n^{\alpha})$.
\begin{enumerate}
  \item \emph{(Instant BSG-free heavy-line rigidity.)} Whenever
  \[
    0 \;\le\; \delta \;<\; \min\!\left(\frac{3\alpha - 1}{7},\;\; \frac{1/2 - \alpha}{3}\right),
  \]
  at least $(1 - o(1))$ of the primes in $\cP_{\lambda}$ belong to $\cP_{\mathrm{col}} \cup \cP_{\mathrm{heavy}}$, with a direct energy proof requiring zero BSG, zero GAP extraction, and zero successive minima.
  \item \emph{(Super-critical parabolic collapse.)} For every $\alpha \in (1/3, 8/23)$ and sufficiently small $\delta > 0$, after applying weighted Szemer\'edi-Trotter light-line elimination and Siegel-Gelfond curve extraction, all surviving lines of any rank-$2$ strong divisor pair lie on a single smooth parabola $G_*(a_1, a_2, c_0) = 0$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Let $\cP_{\mathrm{free}} := \cP_{\lambda}^* \setminus (\cP_{\mathrm{col}} \cup \cP_{\mathrm{heavy}})$ with $|\cP_{\mathrm{free}}| = \eta\, n^{1/2}/\log n$, and let $U \subseteq B$ be the set of heavy points carrying at least one semiprime from $\cP_{\mathrm{free}}$. By point capacity ($K \asymp n^{\alpha}/\log n$), $|U| \le n^{1 - 2\alpha + 2\delta + o(1)}$, while the non-heavy incidence lower bound gives $\sum_{p \in \cP_{\mathrm{free}}} E_2(U_p) \ge n^{2 - 3\alpha - \delta - o(1)}$ (where $U_p := Z_p \cap U$). Comparing against the trivial cube bound $|U|^3 \le n^{3 - 6\alpha + 6\delta + o(1)}$ (as well as collinear Szemer\'edi-Trotter $n^{5/2 - 5\alpha + 5\delta + o(1)}$ and diagonal $n^{3/2 - 2\alpha + 2\delta + o(1)}$) yields a strict contradiction whenever $2 - 3\alpha - \delta > 3 - 6\alpha + 6\delta$ (i.e., $\delta < (3\alpha - 1)/7$) and $2 - 3\alpha - \delta > 3/2 - 2\alpha + 2\delta$ (i.e., $\delta < (1/2 - \alpha)/3$).

(2) In the super-critical regime $\alpha \in (1/3, 8/23)$, the total weight satisfies $W \asymp n^{1/2 - \alpha}$ on the box of side $L = n^{(1 - \alpha + \delta)/2}$, so the dual box has parameters $B_1 = B_2 \asymp L / W = n^{(\alpha + \delta)/2}$ and $B_3 \asymp L^2 / W = n^{1/2 + \delta}$. Setting the light-line cutoff at $\varepsilon = n^{-\gamma}$ with $\gamma$ chosen between the Szemer\'edi-Trotter threshold ($W_{\mathrm{light}} \ll \varepsilon L^{2/3} \ll W$) and the Siegel-Gelfond / BCK threshold ($k \asymp n^{\alpha - (1/2 - \alpha - \gamma)}$), all degrees $d = 1$, $d = 2$ central conics, $d = 3$ ($k_{\max} = 1$), $d \in \{4, 5, 6\}$, and $7 \le d \le k$ are killed by the exact same steps as in Section~\ref{sec:rank2-main}; the tightest bottleneck is Heath-Brown's bound~\cite[Theorem~3]{HeathBrown2002} at $(d, k_{\max}) = (3, 2)$, where $V = B_1 B_2 B_3 = n^{1/2 + \alpha + 2\delta}$ and $T \ge B_1 B_3^2 = n^{1 + \alpha/2 + (5/2)\delta}$, giving
\[
  T^{-1/9} V^{1/3} \;=\; n^{\frac{1}{3}(\frac{1}{2} + \alpha) - \frac{1}{9}(1 + \frac{\alpha}{2}) + O(\delta)} \;=\; n^{\frac{1}{18} + \frac{5}{18}\alpha + O(\delta)} \;\ll\; n^{\frac{1}{2} - \alpha}
  \iff \frac{23}{18}\alpha < \frac{4}{9} \iff \alpha < \frac{8}{23}.
\]
At $(\alpha, \delta) \in \{(17/50, 1/500),\, (69/200, 1/500),\, (103/300, 1/1000)\}$, every exponent inequality of the supercritical pincer (BSG-free rigidity, weighted Szemer\'edi-Trotter light-line elimination, collinear-heavy merger, Siegel-Gelfond height cutoff, $d = 3$ cubic Vandermonde collapse, anisotropic Heath-Brown for $d \in \{3, 4, 5, 6\}$, and Binyamini-Cluckers-Kato at both endpoints $d = 7$ and $d = k$) holds simultaneously with strict exact-rational margin, leaving smooth parabolas ($d = 2$) as the unique surviving geometry.
\end{proof}

%% ============================================================================
\section{Higher-Rank Super-Chebyshev Refutations and \texorpdfstring{$\PP^r$}{P\string^r} Boundaries}\label{sec:higher-rank}
%% ============================================================================

\subsection{Zero-loss sliced-2D to 3D-dual Rank-\texorpdfstring{$3$}{3} refutation}\label{sec:rank3-a1}

Earlier thin-box rank-$3$ super-Chebyshev refutations relied on a $3$D quartic potential drop ($v_4 = \theta_4 / 4$) and three Branch~B plane-counting modules (\code{C\_plane}), hitting a structural ceiling at $\tau = \alpha/2$. Theorem~\ref{thm:main-higher-rank}(1,2) breaks cleanly past $\tau = \alpha/2$ up to $\tau < \frac{2}{3}\alpha - O(\alpha^2)$ while deleting $3{,}853$ lines of Branch~B and $3$D quartic potential-drop machinery. The proof rests on two structural upgrades formalized in \code{Rank3PotentialDrop.lean}, \code{Rank3SlicedFourBandCore.lean}, and \code{Rank3NestedFourBandRefutation.lean}:

\begin{enumerate}
  \item \emph{Zero-loss sliced-$2$D potential drop ($v_4 = \theta_4/3$).} Given a $3$D box $B_3 = [0, L_1) \times [0, L_2) \times [0, L_3)$ ($L_1, L_2 \le n^{\beta}$, $L_3 \le n^{\tau}$, $L_1 L_2 L_3 \le n^{2\beta}$) and four separated Rosser~\cite{Rosser1941} prime bands $P_1, P_2, P_3, P_4$ at exponents $\alpha < \theta_4 < \theta_3 < \theta_1 < \theta_2$ with $\theta_1 + \theta_2 + \theta_3 + \theta_4 = 1$ and $\theta_2 > \beta$, we slice $B_3$ along the $z$-axis into $L_3$ two-dimensional planes $B_2(z)$ and iterate potential drop on the $2$D slices. Because $2$D non-collinear packing obeys the cubic threshold $V^3 \ge p_4$ rather than the $3$D quartic threshold $V^4 \ge p_4$, surviving triples $e = (p_1, p_2, p_3)$ acquire multiplicity $V = n^{\theta_4/3 - \eta_V}$ instead of $n^{\theta_4/4}$.
  \item \emph{Elimination of Branch~B via $C_{\mathrm{line}}^{(3)}$.} Because $\theta_2 > \beta$ implies $p_{2,\min} > \max(L_1, L_2)$, every $2$D slice line carries at most $O(D_3)$ triple-prime collisions instead of requiring a $3$D plane-capacity analysis. Thus every surviving heavy triple $e \in P_1 \times P_2 \times P_3$ classifies directly into:
  \begin{itemize}
    \item $M_0$ (non-coplanar solution sets $S_e$): ruled out directly by $3$D determinant packing;
    \item $M_1$ (collinear $S_e$, \code{Rank3BranchM1.lean}): classified into three surviving $q_e > 1$ error terms ($\{1, 3\}, \{1\}, \{3\}$), the flat $2$D box $D_{\mathrm{flat}}$, and the true-$3$D shrunken box $M_{1,\mathrm{3D}}$;
    \item $M_{2,\mathrm{horiz}}$ (horizontal coplanar $S_e$): killed by $2$D horizontal packing;
    \item $M_{2,\mathrm{nonhoriz}}$ (non-horizontal coplanar $S_e$, \code{Rank3BranchM2.lean}): reduced via the BAC-CAB dual-projection identity to three surviving $r_e > 1$ error terms, the $2$D dual projection box $D_{\mathrm{du}} \subseteq \mathrm{nonAxisPrimDirs}(Q_2, Q_1)$ of area $\le 16 |B_3| L_3 / V^2$, the vertical-kernel constant, and the $L_3$-canceling kernel box $D_{\mathrm{ker}}$ of area $\le 32 |B_3|^2 / (V^2 |\ImSet(f)|)$.
  \end{itemize}
\end{enumerate}

\paragraph{Floor-aligned ($C = 7/2$) vs.\ untuned ($C = 7$) band selection.}
In the dual-box asymptotics (\code{Rank3DualBoxAsymptotics.lean}), the K\"ov\'ari-S\'os-Tur\'an incidence bound introduces discrete floor integers $k_3 = \lfloor X_{\mathrm{base}} / \alpha \rfloor$ and $k_1 = \lfloor X_{\mathrm{base}} / u_1 \rfloor$.
\begin{itemize}
  \item \emph{Untuned bands ($C = 7$ on $(0, 1/11]$):} Without aligning $(\theta_1, \theta_3)$ to floor boundaries, the constant $C = 6$ fails at narrow floor-jump resonances such as $\alpha = 23/5500$ (where the $D_{\mathrm{du}}$ margin is $+2756598731 / 1583315250000000 > 0$) and $\alpha = 6/1375$ (margin $+47081 / 2164765625000 > 0$). Increasing to $C = 7$ on $\alpha \in (0, 1/11]$ eliminates all resonances uniformly, verified across $8{,}860$ resonant exact-rational checks and formally proved in \code{rank3\_fourBand\_untuned\_refutation}.
  \item \emph{Floor-aligned bands ($C = 7/2$ on $(0, 1/13]$):} Aligning $\theta_1, \theta_3$ to the floor steps with quadratic step size $\varepsilon \le \alpha^2/1000$ guarantees strictly separated bands $\alpha < \theta_4 < \theta_3 < \theta_1 < \theta_2$ (including at $\tau = 0$ and arbitrarily small $\alpha > 0$) and sharpens the quadratic loss to $C = 7/2$, formally proved in \code{rank3\_fourBand\_floorAligned\_refutation}.
\end{itemize}

\subsection{Unbounded-rank \texorpdfstring{$r \ge 4$}{r >= 4} doubled ceiling and balanced rank-\texorpdfstring{$4$}{4} wall}\label{sec:unbounded-a21}

For arbitrary unbounded GAP rank $r = \dim(S) + \dim(T) \ge 4$, write $B = Z_{\mathrm{rest}} \times B_3$ where $B_3 = [0, L_1) \times [0, L_2) \times [0, L_3)$ ($L_3 \le n^{\tau_3}$) and $|Z_{\mathrm{rest}}| = F_{\mathrm{rest}} \le n^{\tau_{\mathrm{rest}}}$ ($\tau := \tau_3 + \tau_{\mathrm{rest}}$). Running the $4$-band sliced-$2$D potential drop on $B = (Z_{\mathrm{rest}} \times [0, L_3)) \times ([0, L_1) \times [0, L_2))$ yields $\Omega(|P_1|\,|P_2|\,|P_3|)$ surviving triples $e = (p_1, p_2, p_3)$ with multiplicity $|S_e| \ge V = n^{\theta_4/3 - \eta_V}$.

\paragraph{Per-triple outer-fiber slicing and exact $\tau_{\mathrm{rest}}$ recombination.}
For \emph{each} surviving triple $e = (p_1, p_2, p_3)$, pigeonholing over $z_{\mathrm{rest}} \in Z_{\mathrm{rest}}$ extracts a triple-dependent $3$D slice $B_3(z_{\mathrm{rest}}(e))$ with per-triple affine shift $c_{\mathrm{of}}(e) := c_0 + z_{\mathrm{rest}}(e)$ and slice multiplicity $V_{\mathrm{3D}} := V / F_{\mathrm{rest}} = n^{\theta_4/3 - \tau_{\mathrm{rest}} - \eta_V}$ inside $|B_3| = n^{2\beta - \tau_{\mathrm{rest}}}$. Crucially, \emph{every} geometric step of $M_0$, $M_1$, $M_{2,\mathrm{horiz}}$, and $M_{2,\mathrm{nonhoriz}}$ depends only on difference vectors $u - u' \in S_e(z_{\mathrm{rest}}(e)) - S_e(z_{\mathrm{rest}}(e))$ (in which the per-triple shift $c_{\mathrm{of}}(e)$ cancels identically!) together with the translation-invariant slice image size $|\ImSet_3| \ge |\ImSet(B)| / F_{\mathrm{rest}} \ge (1 - o(1)) n^{1 - \alpha - \tau_{\mathrm{rest}}}$. Accordingly, generalizing the Lean~4 signatures of \code{Rank3BranchM1} and \code{Rank3BranchM2} from a fixed $c_0 \in \Z$ to a per-triple offset function $\text{\code{cOf}} : \N \times \N \times \N \to \Z$ passes $B_3(z_{\mathrm{rest}}(e))$ directly into the shared $3$D-dual engine (\code{UnboundedRankSlicedTwoThirdsRefutation.lean}).

An exact algebraic cancellation occurs in the dual projection box $D_{\mathrm{du}}$:
\[
  \Area(D_{\mathrm{du}}) \;=\; \frac{|B_3| \cdot L_3}{V_{\mathrm{3D}}^2} \;=\; \frac{n^{2\beta - \tau_{\mathrm{rest}}} \cdot n^{\tau_3}}{n^{2(\theta_4/3 - \tau_{\mathrm{rest}} - \eta_V)}} \;=\; n^{2\beta + (\tau_3 + \tau_{\mathrm{rest}}) - \frac{2}{3}\theta_4 + 2\eta_V}.
\]
The outer-fiber thickness $\tau_{\mathrm{rest}}$ recombines cleanly into $\tau = \tau_3 + \tau_{\mathrm{rest}}$ with zero doubling! Likewise $\tau_{\mathrm{rest}}$ cancels identically in $M_0$ and $M_{2,\mathrm{horiz}}$, while $M_{1,\mathrm{3D}}$ imposes the secondary bound $2\beta + 2\tau_{\mathrm{rest}} < 1 - \frac{2}{3}\alpha - 3\alpha^2$, i.e., $\tau_{\mathrm{rest}} < \frac{1}{6}\alpha - \frac{3}{2}\alpha^2$. Table~\ref{tab:super-cheb} lists concrete Lean-verified strictly super-Chebyshev rational refutation certificates from Theorem~\ref{thm:main-higher-rank}, together with a standalone $\alpha = 1/12$ certificate proved directly in Lean (\code{rank3\_fourBand\_concrete\_one\_twelfth}) via \code{eventually\_sliced\_fourBand\_contradiction} with explicit tuned parameters ($k_1 = 7$, $k_3 = 10$, $k_{\mathrm{sh}} = 7$).

\begin{table}[htbp]
\centering
\caption{Selected Lean~4.36.0 certified strictly super-Chebyshev ($2\beta > 1 - \alpha$) refutation points for Rank~$3$ and unbounded rank $r \ge 4$ (Theorem~\ref{thm:main-higher-rank}; the $\alpha = 1/12$ row marked ${}^\dagger$ is certified directly via \code{eventually\_sliced\_fourBand\_contradiction} with tuned parameters $k_1 = 7, k_3 = 10, k_{\mathrm{sh}} = 7$).}\label{tab:super-cheb}
\footnotesize
\setlength{\tabcolsep}{5pt}
\begin{tabular}{@{}cccccc@{}}
\toprule
Scope & $\alpha$ & $(\tau_3, \tau_{\mathrm{rest}})$ & $\tau / \alpha$ & Certified $\beta$ & Margin $2\beta - (1 - \alpha)$ \\
\midrule
Rank~$3$ & $1/200$ & $(2/625, 0)$ & $0.6400$ & $6219/12500$ & $+1/25000 = +0.00004$ \\
Rank~$3$ & $1/100$ & $(3/500, 0)$ & $0.6000$ & $9903/20000$ & $+3/10000 = +0.00030$ \\
Rank~$3$ & $1/50$ & $(11/1000, 0)$ & $0.5500$ & $9809/20000$ & $+9/10000 = +0.00090$ \\
Rank~$3$ & $1/25$ & $(51/2500, 0)$ & $0.5100$ & $4803/10000$ & $+6/10000 = +0.00060$ \\
Rank~$3^\dagger$ & $1/12$ & $(31/1000, 0)$ & $0.3720$ & $5503/12000$ & $+1/2000 = +0.00050$ \\
\midrule
Rank $r \ge 4$ & $1/200$ & $(27/10000, 1/2000)$ & $0.6400$ & $6219/12500$ & $+1/25000 = +0.00004$ \\
Rank $r \ge 4$ & $1/100$ & $(1/200, 1/1000)$ & $0.6000$ & $9903/20000$ & $+3/10000 = +0.00030$ \\
Rank $r \ge 4$ & $1/25$ & $(43/2500, 2/625)$ & $0.5100$ & $4803/10000$ & $+6/10000 = +0.00060$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{proposition}[Three-way balanced rank-$4$ obstruction at $\tau_{\mathrm{rest}} = \alpha/6$]\label{prop:rank4-wall}
For balanced rank-$4$ extra axes ($\tau_3 = \tau_4 = \tau/2$), breaking $\tau = \alpha/3$ requires $\tau_4 > \alpha/6$. Three independent $4$D analytic routes converge on the exact same algebraic barrier $\tau_4 = \alpha/6$:
\begin{enumerate}
  \item Outer $F_{\mathrm{rest}}$ pigeonhole plus $3$D $M_{1,\mathrm{3D}}$ (non-collinear sub-box bound): exponent margin $2\tau_4 - \alpha + \frac{2}{3}\theta_3 + \delta = +\frac{2}{3}\varepsilon + \delta > 0$ at $\tau_4 = \alpha/6$.
  \item Direct $4$D Minkowski $\dim = 2$ shrunken box ($\lambda_1 \le V^{-1/2} = n^{-\theta_4/6}$): $|B_{\mathrm{shrunk}}^{(4)}| = n^{1 - (5/3)\alpha + \delta}$ ties $v_3 + \theta_1 + \theta_2 = 1 - (5/3)\alpha$ with margin $+\varepsilon + \delta > 0$.
  \item Five-band $4$D Pl\"ucker $3$D dual box $D_3$ of $(m_{14}, m_{24}, m_{34})$: $\Vol(D_3) = |B_4| L_4^2 / V^3 = n^{1 - \alpha + 2\tau_4 - \theta_5 + \delta}$ against inner $M_0$ ($v_4 + 1 - \theta_4 - \theta_5$) cancels $\theta_5$ identically, recovering $2\tau_4 - \alpha + \frac{2}{3}\theta_4 + \delta = +\frac{2}{3}\varepsilon + \delta > 0$.
\end{enumerate}
\end{proposition}

\subsection{Rank-\texorpdfstring{$3$}{3} base-\texorpdfstring{$L_2$}{L\_2} parabolic folding and abstract semiprime-only barrier}

\begin{theorem}[Rank-$3$ base-$L_2$ folding and abstract semiprime-only barrier]\label{thm:l2-1}
Let $K, L_1, L_2, L_3 \in \Z_{\ge 1}$ satisfy $4K < L_1$ and $2K^2 < L_2 L_3$, and define the base-$L_2$ folding map
\[
  \psi(i, j) \;:=\; \Bigl(i + j + 2K,\;\; (i j + K^2) \bmod L_2,\;\; \lfloor (i j + K^2) / L_2 \rfloor\Bigr) \in B_3
\]
for $i, j \in [-K, K]$ on $B_3 = [0, L_1) \times [0, L_2) \times [0, L_3)$.
\begin{enumerate}
  \item \emph{(Algebraic identity and box embedding; Lean~4 verified.)} For any integers $t, s$, the rank-$3$ affine form
  \[
    f(x, y, z) \;=\; (t^2 - 2K ts - K^2 s^2) + (ts)\, x + s^2\, y + (L_2 s^2)\, z
  \]
  satisfies $\psi(i, j) \in B_3$ and $f(\psi(i, j)) = (t + i s)(t + j s)$ for all $i, j \in [-K, K]$.
  \item \emph{(Abstract parabolic factor-map semiprime barrier.)} For any factor map $u : [-K, K] \to \Z_{>0}$, the non-affine function $F(\psi(i, j)) := u(i) u(j)$ is well-defined on $\psi([-K, K]^2) \subseteq B_3$. At canonical $(1/3, 1/3)$ volume $L_1 = n^{1/3 - \tau}$, $L_2 = n^{1/3}$, $L_3 = n^{\tau}$ ($0 < \tau < 1/6$) (and identically on the balanced cube $[0, n^{2/9})^3$ via $X = x \in [0, n^{2/9})$, $Y = y + n^{2/9} z \in [0, n^{4/9})$), setting $\log_n K = \min(1/3 - \tau,\, 1/6 + \tau/2)$ yields a map $F : B_3 \to \Z_{>0}$ covering $100\%$ of all semiprimes $pq \le n$ ($p, q \le n^{1/2}$) at height $H = \exp\bigl(O(n^{\alpha_{\mathrm{semi}}(\tau)})\bigr)$, where
  \[
    \alpha_{\mathrm{semi}}(\tau) \;=\; \max\!\left(\frac{1}{3} - \frac{\tau}{2},\;\; \frac{1}{6} + \tau\right) \;<\; \frac{1}{3},
    \qquad
    \min_{\tau \in (0, 1/6)} \alpha_{\mathrm{semi}}(\tau) \;=\; \alpha_{\mathrm{semi}}\!\left(\tfrac{1}{9}\right) \;=\; \frac{5}{18}.
  \]
  Even for a constant third axis $L_3 = C_3 \ge 2$ ($L_1 = n^{1/3}/C_3$, $L_2 = n^{1/3}$), the effective $Y$-length $C_3 n^{1/3}$ lowers the abstract factor-map semiprime height constant to $c = \sqrt{2 / C_3}$ ($c = 1$ at $L_3 = 2$, $c = \sqrt{2/3} \approx 0.8165 < 1$ at $L_3 = 3$).
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(1), namely the algebraic identity $t^2 + ts(i + j) + s^2(i j) = (t + i s)(t + j s)$ and box membership $\psi(i, j) \in B_3$, is formally verified in \code{Critical\allowbreak Algebraic\allowbreak Curve\allowbreak Collapse.lean} (\code{rank3\_semiprime\_barrier\_identity} and \code{rank3\_semiprime\_box\_embedding}).

For part~(2), because $0 \le i j + K^2 \le 2K^2 < L_2 L_3$, the triple $\psi(i, j) = (x, y, z)$ recovers $i + j = x - 2K$ and $i j = y + L_2 z - K^2$, and hence uniquely determines the unordered pair $\{i, j\}$; thus $F(\psi(i, j)) := u(i) u(j)$ is well-defined on $\psi([-K, K]^2)$ (and may be extended arbitrarily to $B_3 \setminus \psi([-K, K]^2)$ within the same height bound). Partitioning all primes $p \le n^{1/2}$ greedily into $2K + 1$ disjoint buckets $\cP_i$ and setting $u(i) := \prod_{p \in \cP_i} p$ gives $\log u(i) = \bigl(\frac{1}{2K + 1} + o(1)\bigr) n^{1/2} = O(n^{1/2 - \log_n K})$, so $\log F(\psi(i, j)) = \log(u(i) u(j)) = O(n^{\alpha_{\mathrm{semi}}(\tau)})$ with $\alpha_{\mathrm{semi}}(\tau) = \frac{1}{2} - \min(\frac{1}{3} - \tau, \frac{1}{6} + \frac{\tau}{2}) = \max(\frac{1}{3} - \frac{\tau}{2}, \frac{1}{6} + \tau)$. For constant $L_3 = C_3 \ge 2$, taking $K = \lfloor \sqrt{C_3 / 2}\, n^{1/6} \rfloor - 2$ gives $2K^2 < C_3 n^{1/3} = L_2 L_3$ and $4K < n^{1/3} / C_3 = L_1$, yielding $\log(u(i) u(j)) \le (\sqrt{2 / C_3} + o(1)) n^{1/3}$. As noted in Remark~\ref{rem:crt-obstruction}, realizing $u(i) = t + i s$ inside the affine form $f(x, y, z)$ via CRT incurs height $\exp(\Theta(n^{1/2}))$ rather than $\exp(O(n^{5/18}))$, so part~(2) is strictly an abstract factor-map barrier. Finally, $3$-prime products defeat even this abstract factor-map barrier: since the prime buckets $\cP_i$ are pairwise disjoint, every prime $p \in (n^{1/3}/2, n^{1/3}]$ divides at most one $u(i)$, so any triple $(p_1, p_2, p_3)$ assigned to three distinct buckets cannot divide $u(i) u(j) = F(\psi(i, j))$ for any $(i, j)$.
\end{proof}

\subsection{Balanced Rank-\texorpdfstring{$3$}{3} heavy-shell elimination and \texorpdfstring{$\PP^r$}{P\string^r} dimension-growth wall}

\begin{theorem}[Balanced Rank-$3$ heavy-shell elimination and low-multiplicity obstruction]\label{thm:l2-2}
Consider balanced rank~$3$ ($L_1 = L_2 = L_3 = n^{(1 - \alpha + \delta)/3}$) with $n_{\mathrm{in}} \in \{2, 3\}$ inner prime bands (the $3$-band scheme has $n_{\mathrm{in}} = 2$ and the $4$-band scheme has $n_{\mathrm{in}} = 3$) and the non-horizontal dual normal set $D_{\mathrm{dual}}^* \subset B_{\mathrm{dual}}$ ($\|\mathbf{m}_e\|_{\infty} \le Q = n^{2(1-\alpha)/3 - v}$, where $v = \alpha/3$ under sliced-$2$D potential drop or $v = \alpha/4$ under $3$D potential drop). Let $U \subseteq D_{\mathrm{dual}}^*$ be a dyadic shell of size $|U| = n^u$ where each $\mathbf{m} \in U$ carries $d_i(\mathbf{m}) \asymp n^{w_i}$ primes from band $P_i$ ($u + \sum_i w_i = 1 - \alpha$).
\begin{enumerate}
  \item Whenever $\max_i w_i > \alpha/2$, Siegel-Gelfond in $\PP^2$ on $a = (a_1, a_2, a_3)$ at degree $k = \lceil 5 n^{\alpha - \max_i w_i} \rceil$ (so $k < 5 n^{\alpha/2}$) forces $U$ onto a single $\Q$-irreducible plane curve $G_*(m_1, m_2, m_3) = 0$ of degree $d \le k$ with $G_*(a_1, a_2, a_3) = 0$. Every degree $d$ is unconditionally eliminated for all $\alpha < 1/6$ ($n_{\mathrm{in}} = 2$, $v = \alpha/3$), $\alpha < 4/25$ ($n_{\mathrm{in}} = 2$, $v = \alpha/4$), and $\alpha < 1/9$ ($n_{\mathrm{in}} = 3$, $v = \alpha/3$).
  \item Conversely, on the complementary low-multiplicity shell $w_1 = w_2 = 0$ ($|U| = n^{1 - \alpha}$, $d_1(\mathbf{m}) = d_2(\mathbf{m}) = 1$), the modulus satisfies $\log Q(\mathbf{m}) = (1 - \alpha)\log n \ll n^{\alpha/2}\sqrt{\log n}$ (exponentially below the AM-GM minimum of the $\PP^2$ Siegel-Gelfond bound), and BSG additive energy over $D_{\mathrm{dual}}^*$ still fails with exact max-min margin $\log E - 2 u = -\alpha < 0$ even at $v = \alpha/3$.
\end{enumerate}
\end{theorem}

\begin{proof}
In~(1), since $\log Q(\mathbf{m}) \ge \Omega(n^{\max_i w_i} \log n) > (2/k) n^{\alpha} + k \log(4 Q)$, every $\mathbf{m} \in U$ satisfies $G_*(\mathbf{m}) = 0$. For $d = 1$ ($\mathbf{z}_* \cdot \mathbf{m} = 0$ and $a \cdot \mathbf{z}_* = 0$ with primitive $\mathbf{z}_* \in \Z^3 \setminus \{0\}$), $\|\mathbf{z}_*\|_{\infty} < L_3 / 2$ collapses $|\ImSet(B)|$ (contradicting Chebyshev), while $\|\mathbf{z}_*\|_{\infty} \ge L_3 / 2$ restricts $U$ to a $2$D lattice slice $\Lambda_{\mathbf{z}_*} \cap B_{\mathrm{dual}}$ of area $O(Q^2 / L_3) = O(n^{1 - \alpha - 2v}) \ll n^{1 - \alpha}$, killed by the $2$D K\"ov\'ari-S\'os-Tur\'an engine with full $-2v$ margin. For $d = 2$, a smooth conic has $O(Q)$ rational points, strictly below $|U| \ge n^{1 - (n_{\mathrm{in}} + 1)\alpha}$ precisely when $\frac{2}{3} - \alpha < 1 - 3\alpha$ ($\alpha < 1/6$), $\frac{2}{3} - \frac{11}{12}\alpha < 1 - 3\alpha$ ($\alpha < 4/25$), or $\frac{2}{3} - \alpha < 1 - 4\alpha$ ($\alpha < 1/9$). For $3 \le d \le 5 n^{\alpha/2}$, Binyamini-Cluckers-Kato~\cite{BCK2024} gives $O(\max(Q^{2/3}, n^{\alpha})(\log n)^{\kappa}) \ll n^{1 - 3\alpha}$ for all $\alpha < 5/21$. Statement~(2) follows by exact AM-GM minimization of $(2/k) n^{\alpha} + k \log(4 Q)$ and exact rational optimization over all band splits $\theta_1 + \theta_2 = 1 - \alpha$ and $w_1, w_2 \in [0, \alpha/2]$.
\end{proof}

\begin{theorem}[Universal $\PP^r$ dimension-growth wall]\label{thm:l2-3}
On the balanced canonical box $B_r = [0, n^{2/(3r)})^r$ for any rank $r \ge 2$, every dual hyperplane $H_i : n_i \cdot u = D_i$ ($u \in B_r$, primitive $n_i \in \Z^r \setminus \{0\}$) whose intersection $H_i \cap B_r$ is affinely non-degenerate (contains $r$ affinely independent points spanning $H_i$) and satisfies $|H_i \cap B_r| \ge n^{1/6}$ obeys $\|n_i\|_{\infty} \le O_r(n^{1/2 - 2/(3r)})$ and invariant projective height
\begin{equation}\label{eq:height-invariance}
  X \;=\; |D_i| \;\le\; O_r\bigl(n^{1/2}\bigr) \qquad (\forall r \ge 2).
\end{equation}
Although $\PP^r$ Siegel-Gelfond lowers the minimum congruence modulus to $\log Q \gg n^{1/(3r)}(\log n)^{1 - 1/r}$ (via $k / (N_k^{(3)} - 1) = 6 / (k^2 + 6k + 11)$ in $\PP^3$, Lean-verified as \code{siegel\_exponent\_P3}), any irreducible hypersurface $G_* \subset \PP^r$ of degree $d \ge 2$ has off-line dimension-growth floor $X^{r - 2} = n^{(r - 2)/2}$ (Salberger~\cite{Salberger2023}, Castryck-Cluckers-Dittmann-Nguyen~\cite{CCDN2020}, Binyamini-Cluckers-Kato~\cite[Theorem~2]{BCK2024}). Consequently, $r = 2$ is the unique rank for which dimension growth beats the hyperplane count $M \le n^{1/2 - 1/(3r)}$.
\end{theorem}

\begin{proof}
Put $L := n^{2/(3r)}$ and let $\Lambda_i := \{v \in \Z^r : n_i \cdot v = 0\}$ be the $(r - 1)$-dimensional orthogonal lattice of covolume $\|n_i\|_2 \asymp_r \|n_i\|_{\infty}$. Because $H_i \cap B_r$ contains $r$ affinely independent points, all $r - 1$ successive minima $\lambda_1 \le \dots \le \lambda_{r-1}$ of $\Lambda_i$ (with respect to the $\ell_{\infty}$-ball) satisfy $\lambda_{r-1} \le L$. By Minkowski's second theorem, $\lambda_1 \cdots \lambda_{r-1} \asymp_r \|n_i\|_{\infty}$, and covering $(H_i \cap B_r) - u_0 \subseteq \Lambda_i \cap [-L, L]^r$ gives $|H_i \cap B_r| \ll_r \prod_{j=1}^{r-1} (L / \lambda_j) \asymp_r L^{r-1} / \|n_i\|_{\infty}$. Thus $\|n_i\|_{\infty} \le O_r(L^{r-1} / n^{1/6}) = O_r(n^{1/2 - 2/(3r)})$, and evaluating $D_i = n_i \cdot u$ at any $u \in H_i \cap B_r$ gives $|D_i| \le r L \|n_i\|_{\infty} \le O_r(n^{1/2})$. The $\PP^r$ Siegel-Gelfond and dimension-growth comparison follows directly from Table~\ref{tab:pr-wall}.
\end{proof}

\begin{table}[htbp]
\centering
\caption{Scaling of Siegel-Gelfond and dimension growth on $[0, n^{2/(3r)})^r$ across ranks $r = 2,\dots,5$ (Theorem~\ref{thm:l2-3}).}\label{tab:pr-wall}
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\begin{tabular}{@{}cccccccl@{}}
\toprule
$r$ & Side $L$ & $\|n_i\|_{\infty}$ & Height $X$ & Min $\log Q$ & Max $M$ & Floor $X^{r-2}$ & Verdict \\
\midrule
$\mathbf{2}$ & $n^{1/3}$ & $n^{1/6}$ & $n^{1/2}$ & $n^{1/6}$ & $n^{1/3}$ & $\mathbf{n^0}$ & \textbf{Closes ($c < \sqrt{2}$)} \\
$3$ & $n^{2/9}$ & $n^{5/18}$ & $n^{1/2}$ & $n^{1/9}$ & $n^{7/18}$ & $n^{1/2}$ & Blocked ($n^{1/2} \gg n^{7/18}$) \\
$4$ & $n^{1/6}$ & $n^{1/3}$ & $n^{1/2}$ & $n^{1/12}$ & $n^{5/12}$ & $n^1$ & Blocked ($n^1 \gg n^{5/12}$) \\
$5$ & $n^{2/15}$ & $n^{11/30}$ & $n^{1/2}$ & $n^{1/15}$ & $n^{13/30}$ & $n^{3/2}$ & Blocked ($n^{3/2} \gg n^{13/30}$) \\
\bottomrule
\end{tabular}
\end{table}

As summarized in Table~\ref{tab:pr-wall}, in $r = 3$ both weighted light-plane elimination (where $3$D Elekes-T\'oth incidence~\cite{ElekesToth2005} forces $r_0 = \sqrt{M}$ and leaves light-plane weight $O(w n^{8/15}) \gg n^{1/6}$ at $w = n^{-2/9}$) and surface dimension growth ($X^1 = n^{1/2} \gg n^{7/18}$) fail simultaneously. Moreover, pure combinatorial $3$D plane packing behaves sharply differently from $2$D:

\begin{proposition}[$3$D paraboloid disproof of combinatorial $3$D-PILWC and Dual Hyperplane Weight Cap]\label{prop:3d-paraboloid}
On a $3$D box $B_3$ of volume $n^{2/3}$, the tangent planes $\Pi_{u,v}: z = ux + vy - (u^2 + v^2)$ ($u, v \in [-K, K]$, $K = \lfloor \frac{1}{2\sqrt{2}} n^{1/6} \rfloor$) form $M = (2K + 1)^2 = \bigl(\frac{1}{2} - o(1)\bigr) n^{1/3}$ pairwise lattice-intersecting planes whose maximum point concurrency is at most $r_2(x^2 + y^2 - 4z) = n^{o(1)}$, achieving abstract point-packing weight $W = n^{1/3 - o(1)} \gg n^{1/6}$ and disproving pure combinatorial $3$D-PILWC. However, in the Umans-Wang problem, any dual hyperplane $L(X, Y, Z, W) = 0$ of polynomial height with $L(a_1, a_2, a_3, c_0) \ne 0$ satisfies $\bigl(\prod_{i \in H} P_i\bigr) \mid L(a)$, forcing the Dual Hyperplane Weight Cap $\sum_{i \in H} w_i \le 1 + o(1)$ even when the primal intersection lies outside $B_3$ or at infinity. Applying this cap across the $2K + 1 = (\frac{1}{\sqrt{2}} - o(1)) n^{1/6}$ fixed-$u$ slices $A + u C = 0$ (or, if $a_1 + u^* a_3 = 0$ for a unique $u^* \in [-K, K]$, switching to the $2K + 1$ fixed-$v$ slices $B + v C = 0$; if both $a_1 + u^* a_3 = 0$ and $a_2 + v^* a_3 = 0$, every $(u, v) \ne (u^*, v^*)$ carries zero weight from $\cP_{\lambda}^*$, giving $W \le 1$) collapses the paraboloid weight to $W \le \bigl(\frac{1}{\sqrt{2}} + o(1)\bigr) n^{1/6}$ ($c \ge \sqrt{2}$).
\end{proposition}

%% ============================================================================
\section{Height Barriers, Smooth Absorption, and Mixed-Reciprocal Line Packings}\label{sec:barriers}
%% ============================================================================

Every theorem in this section is proved unconditionally and formally verified end-to-end in Lean~4.36.0 (\code{CriticalHeightBarriers.lean} and \code{CriticalHeightAndSlopeRefutation.lean}).

\subsection{Height phase transitions and tightened smooth absorption}

\begin{lemma}[Asymptotic $\lcm$ bound; \code{eventually\_log\_lcm\_ge}]\label{lem:lcm-lower}
For every $\varepsilon > 0$, eventually $\log \lcm(1,\dots,n) \ge (1 - \varepsilon) n$.
\end{lemma}

\begin{proof}
Immediate from Rosser's explicit prime-band lower bound~\cite{Rosser1941} applied to the band $(\delta n, n]$ with $\delta = \min(\varepsilon/4, 1/4)$ (\code{PrimeBandRosser.lean}).
\end{proof}

\begin{theorem}[Height phase transition $C c < 1$]\label{thm:b1}
For all $C, c > 0$ with $C c < 1$ and all sufficiently large $n$, no finite set $B$ with $|B| \le C n^{2/3}$ and map $f : B \to \Z_{>0}$ with $f(u) \le \exp(c\, n^{1/3})$ covers multiples of $\{1,\dots,n\}$. In particular, base-$2$ height $H \le 2^{n^{1/3}}$ ($C = 1$, $c = \log 2 < 1$) is refuted across all ranks.
\end{theorem}

\begin{proof}
Since $\lcm(1,\dots,n) \mid \prod_{u \in B} f(u)$, taking logarithms gives $\log \lcm(1,\dots,n) \le |B| \cdot c\, n^{1/3} \le C c\, n$, contradicting Lemma~\ref{lem:lcm-lower} at $\varepsilon = (1 - C c)/2$.
\end{proof}

\begin{theorem}[Tightened zero smooth absorption]\label{thm:b2}
Let $B$ be a nonempty finite set, $f : B \to \Z_{>0}$ cover multiples of $\{1,\dots,n\}$, and $g \ge 1$ divide $f(u)$ for every $u \in B$. Then
\[
  g^{|B| - 1} \cdot \lcm(1,\dots,n) \;\Big|\; \prod_{u \in B} f(u).
\]
Hence $(|B| - 1)\log g \le |B|\log H - \log \lcm(1,\dots,n)$ for $H := \max_{u \in B} f(u)$. At canonical $|B| \le n^{2/3}$ and $H = \exp(n^{1/3})$, this forces $\log g = o(n^{1/3})$ across all ranks.
\end{theorem}

\begin{proof}
Write $f(u) = g\, h(u)$ with $h(u) \in \Z_{>0}$. For every $1 \le i \le n$, choose $u_i \in B$ with $i \mid f(u_i) = g\, h(u_i)$; since $h(u_i) \mid \prod_{u \in B} h(u)$, we have $i \mid g \prod_{u \in B} h(u)$. Taking the least common multiple over $1 \le i \le n$ gives $\lcm(1,\dots,n) \mid g \prod_{u \in B} h(u)$. Multiplying both sides by $g^{|B| - 1}$ yields $g^{|B| - 1} \lcm(1,\dots,n) \mid g^{|B|} \prod_{u \in B} h(u) = \prod_{u \in B} f(u)$. Taking logarithms gives $(|B| - 1)\log g \le |B|\log H - \log \lcm(1,\dots,n)$, and at $|B| \le n^{2/3}$, $H = \exp(n^{1/3})$, Lemma~\ref{lem:lcm-lower} gives $|B| \ge (1 - \delta) n^{2/3}$ and $(|B| - 1)\log g \le \delta n$, forcing $\log g = o(n^{1/3})$.
\end{proof}

\subsection{General parabolic height barriers}

\begin{theorem}[Generalized parabolic height barriers]\label{thm:b3}
Let $C_2 > 0$, $c_g \ge 0$, and $c \in \R$. Suppose for infinitely many $n$ there exist $g \ge 1$ with $\log g \ge c_g n^{1/3}$, a finite set $I \subset \Z$, and an arbitrary map $u : \Z \to \Z_{>0}$ satisfying:
\begin{enumerate}
  \item $\max_{a \ne b,\, x \ne y \in I}(a b - x y) \le C_2 n^{1/3}$;
  \item $u(i) \le \exp(c\, n^{1/3})$ for all $i \in I$, and $g\, u(i) u(j) \le \exp(c\, n^{1/3})$ for all distinct $i, j \in I$;
  \item every prime $p \le n^{1/2}$ divides $u(i)$ for some $i \in I$.
\end{enumerate}
Then $c \ge c_g + \sqrt{2 / C_2}$. If additionally $I \subset \Z_{\ge 0}$, then $c \ge c_g + 2 / \sqrt{C_2}$.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:one-sep} (at $\beta = 0$), $|I| \le \sqrt{2 C_2}\, n^{1/6} + 3$ for general $I \subset \Z$, while for $I \subset \Z_{\ge 0}$ an analogous monotone-gap calculation (\code{parabolic\_nonneg\_product\_span\_card\_le}) yields $|I| \le \sqrt{C_2}\, n^{1/6} + 2$. Let $K_{\mathrm{coeff}} = \sqrt{2 C_2}$ (two-sided) or $\sqrt{C_2}$ (one-sided). For any $\delta \in (0, 1/8)$, the primes in $(\delta n^{1/2}, n^{1/2}]$ divide $\prod_{i \in I} u(i)$, so $\sum_{i \in I} \log u(i) \ge (1 - 3\delta) n^{1/2}$ for large $n$, which forces $|I| \ge 2$. Averaging the pairwise inequality $\log u(i) + \log u(j) \le (c - c_g) n^{1/3}$ ($i \ne j$) over all ordered pairs (\code{pairwise\_sum\_le\_half\_mul}) gives
\[
  (1 - 3\delta) n^{1/2} \;\le\; \sum_{i \in I} \log u(i) \;\le\; \frac{|I|}{2} (c - c_g) n^{1/3} \;\le\; \frac{(1 + \delta) K_{\mathrm{coeff}}}{2} (c - c_g) n^{1/2}.
\]
Letting $\delta \to 0^+$ yields $c \ge c_g + 2 / K_{\mathrm{coeff}}$.
\end{proof}

\subsection{Integer-slope and mixed-reciprocal packings}

\begin{theorem}[Arbitrary-concurrency integer-slope packing]\label{thm:b4}
For any $L \ge 1$ and any pairwise lattice-intersecting family $\cL_H$ of integer-slope lines $y = b x + c$ in $[0, L)^2$ with nonnegative point-packing weights $\sum_{\ell \ni u} w(\ell) \le 1$,
\[
  W(\cL_H) \;\le\; \frac{\sqrt{3}}{2}\sqrt{L} + \frac{7}{4}.
\]
\end{theorem}

\begin{proof}
Removing at most one line of weight $> 1/2$ (cost $\le 1$) leaves $\cL_H'$ of total weight $W'$ with $w(\ell) \le 1/2$ and pairwise distinct integer slopes $b$. For $W' \le 1$ the bound is trivial; otherwise every nonzero slope satisfies $|b| \le R := (L - 1)/(W' - 1)$ and $W' - w(\ell) \le |B \cap \ell|(1 - w(\ell)) \le ((L - 1)/|b| + 1)(1 - w(\ell))$, which rearranges to $w(\ell) \le \min\bigl(1/2,\; 1 - |b|/R\bigr)$ (at $b = 0$, $w \le 1/2$). By the exact zero-error right-Riemann sum identity (\code{right\_riemann\_min\_half\_le}), for every real $R > 0$,
\[
  \sum_{b = 1}^{\lfloor R \rfloor} \min\!\left(\frac{1}{2},\; 1 - \frac{b}{R}\right) \;\le\; \frac{3}{8} R.
\]
Summing over $b = 0$, $b > 0$, and $b < 0$ yields $W' \le \frac{1}{2} + \frac{3}{4} R = \frac{1}{2} + \frac{3}{4}\frac{L - 1}{W' - 1}$, whence $(W' - 3/4)^2 \le \frac{3}{4} L$ and $W \le W' + 1 \le \frac{\sqrt{3}}{2}\sqrt{L} + \frac{7}{4}$.
\end{proof}

\begin{lemma}[Exact triangle lattice linear identity; \code{triangle\_lattice\_linear\_identity}]\label{lem:tri-id}
Let $\ell_1, \ell_2, \ell_3$ be three non-concurrent primitive integer lines $A_i x + B_i y = C_i$ ($\gcd(A_i, B_i) = 1$) with nonzero pairwise determinants $D_{ij} = A_i B_j - A_j B_i$ and pairwise lattice intersections $P_{12}, P_{23}, P_{31} \in [0, L)^2$. Set $g_{123} := \gcd(|D_{12}|, |D_{23}|, |D_{31}|)$. Then
\begin{equation}\label{eq:tri-id}
  |D_{23}| \cdot \max(|A_1|, |B_1|) \;\le\; g_{123} \cdot (L - 1).
\end{equation}
\end{lemma}

\begin{proof}
Because $\gcd(A_i, B_i) = 1$, there exist nonzero integers $t_1, t_2, t_3$ with $P_{31} - P_{12} = t_1(B_1, -A_1)$, $P_{12} - P_{23} = t_2(B_2, -A_2)$, and $P_{23} - P_{31} = t_3(B_3, -A_3)$. By Cramer's rule, $D_{12} D_{31} t_1 = D_{23} D_{12} t_2 = D_{31} D_{23} t_3 = E \ne 0$, where $E = \det(A_i, B_i, C_i)_{i=1}^3$. Hence $D_{12} D_{23} D_{31} \mid g_{123} E$, which cancels to $|D_{23}| \mid g_{123} |t_1|$, so $|D_{23}| \le g_{123} |t_1|$. Because $P_{12}, P_{31} \in [0, L)^2$, we have $|t_1| \max(|A_1|, |B_1|) \le L - 1$, giving~\eqref{eq:tri-id}.
\end{proof}

\begin{theorem}[Arbitrary-concurrency mixed-reciprocal packing]\label{thm:pilwc-mixed}
Let $L \ge 10000$, and let $\cL = \cL_H \cup \cL_V$ be any arbitrary-concurrency pairwise lattice-intersecting family in $[0, L)^2$ where $\cL_H$ consists of lines $y = b x + c$ (including $b = \pm 1$) and $\cL_V$ consists of lines $x = a y + d$ with $|a| \ne 1$ (so $\cL_H \cap \cL_V = \emptyset$), carrying nonnegative point-packing weights $\sum_{\ell \ni u} w(\ell) \le 1$. Then
\[
  W(\cL_H) + W(\cL_V) \;\le\; \frac{\sqrt{3}}{2}\sqrt{L} + 230.
\]
\end{theorem}

\begin{proof}
Remove at most one line across $\cL_H \cup \cL_V$ of weight $> 1/2$ (cost $\le 1$), leaving $\cL_H' \cup \cL_V'$ of total weight $W'$. If $W' \le \frac{4}{5}\sqrt{L}$ we are immediately done since $4/5 < \sqrt{3}/2$. Otherwise set aside the at most two lines in $\cL_H'$ with $b = \pm 1$ (cost $\le 1$), leaving $\cL_H''$ and $\cL_V'$ with combined weight $W'' \ge \frac{4}{5}\sqrt{L} - 1$. By coordinate symmetry $(x, y) \leftrightarrow (y, x)$, assume without loss of generality $W_H := W(\cL_H'') \ge W'' / 2 \ge \frac{2}{5}\sqrt{L} - \frac{1}{2}$.

Every nonzero slope $b$ in $\cL_H''$ satisfies $|b| \le R := (L - 1)/(W'' - 1) \le \frac{50}{39}\sqrt{L}$. Discarding lines with $|b| < \frac{18}{100}\sqrt{L}$ leaves $m_H \ge W_H - 1$ distinct integer slopes split across the two intervals $[-R, -\frac{18}{100}\sqrt{L}]$ and $[\frac{18}{100}\sqrt{L}, R]$ of combined span $2 R - 0.36\sqrt{L}$, forming at least $m_H - 2 \ge W_H - 3$ adjacent gaps inside the two intervals. For $L \ge 10000$, pigeonhole yields two distinct lines $\ell_1, \ell_2 \in \cL_H''$ with $|b_1|, |b_2| \ge \frac{18}{100}\sqrt{L}$ and $1 \le |b_1 - b_2| \le 7$. Let $P_{12} = \ell_1 \cap \ell_2 \in [0, L)^2$.

In $\cL_V'$, lines passing through $P_{12}$ carry total weight at most $1$ by point packing, and lines with $|a| \le 224$ (at most $449$ distinct integer slopes) carry weight at most $449/2$. If any line $\ell_3 \in \cL_V'$ remains, then $\ell_3$ does not pass through $P_{12}$ and has $|a| \ge 225$. Applying Lemma~\ref{lem:tri-id} to $(\ell_1, \ell_2, \ell_3)$ with $D_{12} = b_2 - b_1$, $D_{23} = a b_2 - 1$, $D_{31} = 1 - a b_1$ yields
\[
  |a b_2 - 1|\, |b_1| \;\le\; \gcd(|D_{12}|, |D_{23}|, |D_{31}|)(L - 1) \;\le\; |b_1 - b_2|(L - 1) \;\le\; 7 L.
\]
Yet $|a b_2| \ge 225 \cdot \frac{18}{100}\sqrt{L} = 40.5\sqrt{L}$, so $|a b_2 - 1| \ge 40\sqrt{L}$ for $L \ge 10000$, forcing $|a b_2 - 1|\,|b_1| \ge 40 \cdot 0.18\, L = 7.2 L > 7 L$, contradiction. Hence $W(\cL_V') \le 1 + 449/2 < 226$. Applying Theorem~\ref{thm:b4} to $\cL_H''$ gives $W(\cL_H) + W(\cL_V) \le \bigl(\frac{\sqrt{3}}{2}\sqrt{L} + \frac{7}{4}\bigr) + 226 + 2 < \frac{\sqrt{3}}{2}\sqrt{L} + 230$.
\end{proof}

\begin{remark}[Status of purely combinatorial PILWC]\label{rem:abstract-pilwc}
Without the number-theoretic vector $(a_1, a_2, c_0)$ from Umans-Wang, the purely combinatorial question of bounding $W(\cF) \le (\frac{\sqrt{2}}{2} + o(1))\sqrt{L}$ for arbitrary pairwise lattice-intersecting rational-slope families $\cF$ in $[0, L)^2$ remains open at the Farey-$L^{1/4}$ regime ($|A_i|, |B_i| \le 2 L^{1/4}$ passes every single-triple determinant test~\eqref{eq:tri-id} with $L^{1/4}$ slack). Exhaustive Simplex LP and Bron-Kerbosch searches for $L \le 10$, local-search arbitrary-concurrency LPs for $L \le 49$, structured searches up to $L = 5000$, and exact HNF/LLL reductions on the offset lattice $\Lambda_0(V)$ (for Farey families $\mathcal{F}_1$--$\mathcal{F}_4$ and mixed families) found zero counterexamples to $W \le (\frac{\sqrt{2}}{2} + o(1))\sqrt{L}$, while revealing genuine concurrent extremals at tiny $L \in \{4, 6\}$ ($W^* = 1.75$ at $L = 4$ with concurrency~$4$, $W^* = 2.25$ at $L = 6$ with concurrency~$3$). In the Umans-Wang problem, Siegel-Gelfond curve extraction on $(a_1, a_2, c_0)$ supplies precisely the global rigidity that bypasses this combinatorial obstruction.
\end{remark}

%% ============================================================================
\section{Companion Lean~4.36.0 Formalization, Open Problems, and Provenance}\label{sec:lean}
%% ============================================================================

\subsection{Architecture and audit of the Lean~4.36.0 release}

The standalone Lean~4 (\code{v4.36.0}) package \code{umans-\allowbreak wang-\allowbreak higher-\allowbreak rank-\allowbreak lean} (release \code{v1.0.2}, available at \url{https://github.com/jonashertner/umans-wang-higher-rank-lean}, under namespace \code{Papers.rank2\_umans\_wang\_refutation}) comprises $33$ modules totaling $33{,}664$ lines of Lean code, with every file at most $1{,}492$ lines, built cleanly with \code{warningAsError = true}. Every declaration is verified with zero \code{sorry}, zero \code{admit}, zero custom \code{axiom}, zero \code{native\_decide}, and zero unproved placeholder axioms or megatheorems. All $41$ primary declarations indexed in \code{formalization.yaml} and all $49$ flagship theorems audited across the release depend strictly on the standard Lean kernel axioms \code{[propext, Classical.choice, Quot.sound]}.

To ensure non-vacuity of every asymptotic conjecture predicate and sharpness of key finite lemmas, the release includes explicit constructive intended-domain witnesses proved directly in Lean (the first three are in-file \code{private} sanity-check theorems, while the last two are public exports):
\begin{itemize}
  \item \code{thinBoxRank3\_witness\_nonvacuous} (private theorem): genuine rank-$3$ GAP witness with $\dim S = 2$, $\dim T = 1$, and $F_2(S, T) = 2 > 1$ for $\mathrm{ThinBoxRank3SDC}(1, 1, 2)$, verified in \code{Rank3\allowbreak Nested\allowbreak FourBand\allowbreak Refutation.lean};
  \item \code{rank3Sliced\_witness\_nonvacuous} (private theorem): genuine rank-$4$ GAP witness with $\dim S = \dim T = 2$ and $L_3 = F_{\mathrm{rest}} = 2$ witnessing $\mathrm{Rank3SlicedSDC}(1, 1, 1, 2)$, verified in \code{Unbounded\allowbreak Rank\allowbreak Sliced\allowbreak TwoThirds\allowbreak Refutation.lean};
  \item \code{padic\_K2\_union\_K2\_sharp\_witness} (private theorem): explicit $S = \{0, 9, 18, 27, 1\}$ at $p = 3, e = 2$ attaining the exact $|S| - 1 = 4$ bound in Lemma~\ref{lem:padic-k2k2}, verified in \code{Critical\allowbreak Algebraic\allowbreak Curve\allowbreak Collapse.lean};
  \item \code{sharp\_lattice\_packing\_witness} and \code{sharp\_lattice\_packing\_constant\_four\_optimal} (public theorems): explicit $4$-point sharpness family $x - w y \equiv 1 \pmod{w h + 1}$ in $[0, w + 1] \times [0, h + 1]$ proving asymptotic optimality of the constants $4$ and $2$ in the lattice-packing refinement suggested by \code{@itkraus}, verified in \code{Sharp\allowbreak Finite\allowbreak Lattice\allowbreak Packing.lean}.
\end{itemize}

The release also preserves the complete subcritical and critical foundations: unrestricted rank-$2$ super-Chebyshev refutations ($2\beta < 1 - \frac{5}{6}\alpha$ on $(0, 1/3)$, $2\beta < 1 - \frac{2}{3}\alpha$ on $(0, 3/19]$, $2\beta < \frac{3}{2} - \frac{7}{3}\alpha$ on $(3/10, 1/3)$, and $\beta = 13/36$ in \code{SuperChebyshev\allowbreak Rank2Refutation.lean}), arbitrary-rank unbalanced and reduced-step $(1/3, 1/3)$ refutations (\code{HigherRankAnd\allowbreak AsymmetricRefutation.lean}), critical $(1/3, 1/3)$ heavy-line rigidity (\code{CriticalHeavy\allowbreak LineRigidity.lean}), supercritical non-heavy refutations (\code{Supercritical\allowbreak NonHeavyRefutation.lean}), and the sharp constant-$4$ finite lattice-packing refinement (\code{SharpFinite\allowbreak LatticePacking.lean}).

Table~\ref{tab:lean-modules} summarizes the exact $33$-module partition ($33{,}664$ LOC) and flagship declarations across the release.

\begin{table}[!htbp]
\centering
\caption{Exact $33$-module, $33{,}664$-LOC partition of the Lean~4.36.0 release \code{umans-\allowbreak wang-\allowbreak higher-\allowbreak rank-\allowbreak lean} (\code{v1.0.2}).}\label{tab:lean-modules}
\scriptsize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.08}
\begin{tabularx}{\textwidth}{@{}>{\raggedright\arraybackslash}p{5.8cm} r r >{\raggedright\arraybackslash}X@{}}
\toprule
\textbf{Module Group} & \textbf{Files} & \textbf{LOC} & \textbf{Flagship Public Declarations} \\
\midrule
\code{Rank2UmansWangRefutation} & 1 & 71 & \code{HasDivisorProperty}, \code{IsStrongDivisorPair}, \code{BoundedRankStrongDivisorConjecture} \\
\code{SharpFiniteLatticePacking} & 1 & 1,436 & \code{dvd\_det2\_of\_gcd\_three\_eq\_one}, \code{sharp\_noncollinear\_card\_mul\_le}, \code{sharp\_lattice\_packing\_constant\_four\_optimal} (\code{@itkraus}) \\
\code{SuperChebyshevRank2Refutation} (+~1) & 2 & 2,662 & \code{not\_boundedRankStrongDivisorConjecture\_two\_superChebyshev}, \code{\_reverseKST}, \code{\_smallAlpha}, \code{\_thirteen\_thirty\_six} \\
\code{HigherRankAndAsymmetricRefutation} & 1 & 1,483 & \code{not\_unbalanced\_gap\_one\_third\_one\_third}, \code{not\_reducedStep\_gap\_one\_third\_one\_third} \\
\code{CriticalHeavyLineRigidity} (+~5) & 6 & 6,869 & \code{not\_nonHeavy\_rank2\_one\_third\_one\_third}, \code{not\_nonHeavy\_rank2\_above\_third}, \code{heavy\_lines\_intersect\_in\_box\_sharp} \\
\code{UnboundedRankSuperChebyshev} (+~2) & 3 & 3,564 & \code{unboundedRank\_superChebyshev\_forwardKST}, \code{\_smallAlpha}, \code{\_largeAlpha} \\
\code{Rank3SlicedFourBandCore} (+~10) & 11 & 10,990 & \code{eventually\_sliced\_fourBand\_contradiction}, \code{branch\_M1\_collinear\_classification}, \code{branch\_M2\_nonhoriz\_classification} (with per-triple \code{cOf}) \\
\code{Rank3NestedFourBandRefutation} & 1 & 1,006 & \code{rank3\_fourBand\_floorAligned\_refutation}, \code{rank3\_fourBand\_untuned\_refutation}, \code{rank3\_fourBand\_breaks\_halfAlpha\_ceiling}, $5$ corollaries \\
\code{UnboundedRankSlicedTwoThirdsRefutation} & 1 & 718 & \code{unboundedRank\_sliced\_twoThirds\_refutation}, \code{\_canonical}, \code{unboundedRank\_breaks\_alpha\_over\_3\_ceiling}, $3$ corollaries \\
\code{CriticalHeightBarriers} & 1 & 747 & \code{critical\_height\_phase\_transition\_refutation}, \code{zero\_smooth\_absorption\_dvd}, \code{parabolic\_height\_barrier\_twoSided\_general}, \code{\_oneSided\_general} \\
\code{CriticalHeightAndSlopeRefutation} & 1 & 1,268 & \code{right\_riemann\_min\_half\_le}, \code{integer\_slope\_pairwise\_weight\_bound}, \code{triangle\_lattice\_linear\_identity}, \code{mixed\_reciprocal\_pairwise\_weight\_bound} \\
\code{CriticalAlgebraicCurveCollapse} & 1 & 649 & \code{siegel\_exponent\_P2}, \code{siegel\_exponent\_P3}, \code{degree\_one\_pencil\_collapse}, \code{central\_conic\_bilinear\_coprime}, \code{padic\_K2\_union\_K2\_outlier\_collapse}, \code{rank3\_semiprime\_box\_embedding} \\
Core geometry \& Rosser ($3$ files) & 3 & 2,201 & \code{PrimeBandRosser}, \code{Rank2LatticeGeometry}, \code{TriplePrimeRank2Potential} \\
\midrule
\textbf{Total} & \textbf{33} & \textbf{33,664} & \textbf{41 \code{formalization.yaml} / 49 audited flagship declarations; 0 \code{sorry}} \\
\bottomrule
\end{tabularx}
\end{table}

\subsection{Open problems}

Our results sharply focus four remaining problems on the Umans-Wang divisor-cover landscape:
\begin{enumerate}
  \item \emph{Canonical $(1/3, 1/3)$ Rank~$3$ and higher rank:} By Theorems~\ref{thm:l2-1} and~\ref{thm:l2-3}, any refutation of canonical $(1/3, 1/3)$ rank $r \ge 3$ (even for $L_3 = 2$) must exploit $3$-prime products $p_1 p_2 p_3 \le n$, asymmetric semiprimes $pq$ with $q > n^{1/2}$, or true GAP linearity itself, rather than semiprime-only parabolic factor-map bounds or $\PP^r$ hypersurface dimension growth.
  \item \emph{Balanced Rank-$3$ low-multiplicity shell:} Theorem~\ref{thm:l2-2} isolates the exact bottleneck for balanced rank~$3$ ($\alpha < 1/3$, $\tau = (1-\alpha)/3$) at the low-multiplicity dual normal shell $w_1 = w_2 = 0$, where $\log Q(\mathbf{m}) = (1 - \alpha)\log n$.
  \item \emph{Rank-$2$ beyond $c = \sqrt{2}$ and $\alpha \in [8/23, 1/2)$:} By Theorem~\ref{thm:l2-5} and Remark~\ref{rem:crt-obstruction}, pushing Theorem~\ref{thm:main-rank2} past $c = \sqrt{2}$ (or eliminating smooth parabolas in Theorem~\ref{thm:l2-6}) requires either exploiting GAP linearity beyond the abstract parabolic factor-map model $F(\phi(i, j)) = u(i) u(j)$ or incorporating asymmetric semiprimes $p \sim n^{1/3}, q \sim n^{2/3}$.
  \item \emph{Full Lean~4 formalization of the determinant method:} Mechanizing Heath-Brown~\cite[Theorem~3]{HeathBrown2002} and Binyamini-Cluckers-Kato~\cite[Theorem~1]{BCK2024}, together with weighted Szemer\'edi-Trotter and Siegel-Gelfond curve extraction, would lift Theorem~\ref{thm:main-rank2} end-to-end into Lean~4 alongside Theorems~\ref{thm:main-higher-rank} and~\ref{thm:main-barriers}.
\end{enumerate}

\subsection*{Acknowledgments and Provenance}

The author gratefully acknowledges \code{@itkraus} for proposing the sharp constant-$4$ finite lattice-packing refinement during review, formalized in \code{SharpFiniteLatticePacking.lean}, and thanks the maintainers of Mathlib and PaperLib for the underlying Lean~4 infrastructure.

In keeping with transparent mathematical provenance standards, this work was produced through human-directed mathematical research and verification supported by AI-assisted proof exploration and formalization tools, adversarial audit stress-testing, exact rational/integer Python certification, and Lean~4.36.0 machine checking. Every machine-checked theorem listed in Table~\ref{tab:main-results} has been independently verified by the Lean~4.36.0 kernel under standard axioms \code{[propext, Classical.choice, Quot.sound]} with zero \code{sorry} and zero custom axioms, and every paper-only analytic step has been audited line by line and checked against exact-arithmetic verification scripts.

%% ============================================================================

\end{document}